\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[hidelinks]{hyperref}
\newsavebox{\tablebox}
\begin{document}

\begin{center}
{\LARGE\bfseries Degree-four characters over a formal disc and surfaces on the Guillera sextic\par}
\medskip
{\large T.J.\ Barton\footnote{ORCID: \href{https://orcid.org/0009-0002-1182-9992}{0009-0002-1182-9992}. Email: \texttt{poof@dxrg.ai}.}\par}
{\small DX Research Group (DXRG Inc.)\par}
\end{center}

\begin{abstract}We study the cost of representing a primitive middle character in two settings. On a smooth quartic or sextic fourfold over a characteristic zero formal disc we compute the relative second character of a graded matrix factorization, including on nonreduced bases. A horizontal Hodge class with rational initial value has an algebraic realization up to a multiple exactly when signed presentations of bounded total width exist at arbitrarily deep orders. We contrast this criterion with lower bounds for prescribed classes before taking the support quotient. On the sextic with product coefficient 10 we bound the least degree of an integral surface with nonzero diagonal invariant projection between 5 and 96. The lower bound allows singular surfaces. The upper bound uses Silaev's surface and Long's intersection argument. We give separate exclusions for three complete intersection types.\end{abstract}

\section*{Introduction}

The residue of a degree \(3d-6\) polynomial on a degree \(d\) fourfold records the middle symbol of a class. Two questions about that symbol have different answers. How much data is needed to realize it compatibly along a formal disc? On one specified fibre, how small can a geometric representative be? The first question leads to a finite type parameter space only after controlling the size of the presentation. In the second question a degeneration at five controls effective degree, while a character calculation detects cancellation in reducible representatives.

Part I proves a criterion for a fixed input. It supplies no general existence theorem for horizontal Hodge classes. Part II can be read independently except for the character interpretation of the equivariant rank bound. We use the algebraic de Rham trace throughout. For codimension two the corresponding topological period is divided by \((2\pi i)^2\).

\textbf{Prior work.} The residue calculation uses the conventions of Griffiths and the complete intersection comparison of Villaflor Loyola [VL]. Eisenbud's periodic resolutions, the Kapustin-Li trace and the Chern character of Polishchuk and Vaintrob [MF] provide the background. Our proof keeps the nilpotents in the base. We use Greenberg [Gr] for approximation and Bloch, Esnault and Kerz [BEK] for the formal deformation theorem. The dimension obstruction uses Mumford's method [Mu]. For the Dwork pencil, Chatzistamatiou [Ch] gives the coniveau comparison with the mirror. Zheng [ZD] studies the Hodge conjecture for Dwork hypersurfaces. See also the discussion by lelong\_ridge [LR] of the generic noninvariant summand. We make no claim of priority for algebraicity away from the invariant summand, or for the invariant cycle at the Guillera point [Si, Lo].

The fourfolds of Mumford type in Zheng [ZM] and Santini [Sa] concern a different Hodge problem. We cite these works to distinguish the scope of the results on abelian varieties from the hypersurface results here. The argument with differential forms below uses Mumford [Mu].

\section*{Part I. Presentations and support}

\subsection*{Relative conventions}

Let \(k\) have characteristic zero, \(R=k[[e]]\), \(A_n=R/(e^{n+1})\), and \(Y=V(F)\subset\mathbf P^5_R\) be smooth of degree \(d=4\) or 6. Write \(Y_n=Y_{A_n}\) and \(X=Y_A\) for \(A=R\) or \(A_n\). Differentials are relative to this base unless indicated. Put \(S=A[x_0,\ldots,x_5]\), \(F_i=\partial_i F\), \(J=(F_i)\), \(R(F)=S/J\), \(m=3d-6\) and \(H=c_1(\mathcal O_X(1))\).

Use \(K_0\) of perfect complexes, equivalently of bundles here by the resolution property. Put \(T=[\mathcal O_X(-1)]\), \(B_H=\langle T^i:i\in\mathbf Z\rangle\). On the thickenings, \(F^j_{\rm supp}K_0\) is generated by perfect complexes exact off closed sets of codimension at least \(j\) in the underlying fibre. Tensoring preserves the support bound. This specifies the filtration even on a nonregular thickening. We use \(F_{\rm Hdg}\) for the Hodge filtration.

Use ordinary cup product with exterior multiplication on Hodge cohomology. The second Hodge character is \(\operatorname{tr}(\operatorname{At}^2)/2\). One can see the normalization by pulling back to the flag bundle. Local connections respecting a filtration give triangular Atiyah cocycles, so traces add on the diagonal. For a line the cocycle is the logarithmic transition differential up to sign. The square divided by two gives \(c_1^2/2\), and pullback is injective by the projective bundle formula. This also gives additivity and agreement with \((c_1^2-2c_2)/2\). These arguments use relative differentials, including for nilpotent coefficients. The primitive projection subtracts the \(H^2\) component using \(\int_X H^4=d\), a unit in all our rings.

The primitive character annihilates \(B_H+F^3_{\rm supp}\) on every thickening. For \(B_H\) use the line formula. For \(F^3_{\rm supp}\), restriction to the complement of the support is injective on \(H^2(X,\Omega^2)\) by the local cohomology sequence. Indeed \(X\) is Cohen-Macaulay by smoothness over an Artin local complete intersection, and the locally free coefficient sheaf has depth at least three along that support. The same proof works in lower degrees. This gives the implication from a quotient equality to the trace equality. No injectivity of the character on the quotient is needed.

\subsection*{Residue coordinates over the base}

Smoothness and Euler's formula show that the partials on the closed fibre have only the affine origin as common zero. They form a regular sequence. The degreewise Koszul complexes are finite free over \(A\). Cancel unit pivots lifting the split exact pairs on the fibre. Only a free module in degree zero can remain, by reduction and Nakayama. The same argument applies to any subsequence and positive powers in any order. Thus the Jacobian pieces are finite free, with Hilbert series \((1+t+\cdots+t^{d-2})^6\), and commute with arbitrary base change. In particular the compatible residue coordinates give a single element of \(R(F)_m\) over \(R\).

We specify all signs in the residue isomorphism. Let \(\Omega=\iota_{\rm Euler}(dx_0\wedge\cdots\wedge dx_5)\), \(I=(i_0<\cdots<i_{r-1})\), \(\Omega_I=\iota_{i_{r-1}}\cdots\iota_{i_0}\Omega\) and \(F_I=\prod_{i\in I}F_i\). On \(D_+(F_i)\) use the primitive projection of the Cech cocycle
\[
             \rho(M)_I=-\frac{M\Omega_I}{2F_I},\qquad |I|=3 .
\]
This fixes our sign for the pole-three Griffiths coordinate. Equivalently use \(+1/2\) with the three contraction operators written in reverse order to the display defining \(\Omega_I\). Comparisons of formulas require the same contraction, cup and supertrace conventions. We prove the required relative formula below, without assuming an arbitrary factorization over a thickening admits a lift.

Let \(\Delta\) be the two conormal boundaries followed by the hypersurface boundary
\[
 H^2(\Omega_X^2)\longrightarrow H^3(\Omega_X^1(-d))
 \longrightarrow H^4(\mathcal O_X(-2d))
 \longrightarrow H^5(\mathbf P^5_A,\mathcal O(-3d)).
\]
The conormal injections use \(dF\wedge\) on the left, and the last injection of sheaves uses multiplication by \(F\). For an ordered list of length \(r\), contracting \(dF\wedge\Omega=d\cdot F\,dx_0\wedge\cdots\wedge dx_5\) gives, on \(X\) in ambient forms,
\[
 \sum_{q=0}^{r-1}(-1)^q F_{i_q}\Omega_{I\setminus i_q}
       =(-1)^{r+1}dF\wedge\Omega_I .
\]
This proves the cocycle assertion and gives successive signs \(-,+\) for lists of length four and five. The final six-index sum upstairs is \(d\cdot F\). Consequently, denoting a top Cech fraction by brackets,
\[
                 \Delta\rho(M)=\frac d2 [M/(F_0\cdots F_5)].                 \tag{A1}\label{eq:A1}
\]
Here are details that make this a coordinate test over \(A\).

\par\noindent\(\bullet\)\enspace \(H^2(\Omega^2_{\mathbf P}|_X)=A H^2\) and \(H^3(\Omega^2_{\mathbf P}|_X)=0\). Use restriction from \(\mathbf P^5\) and the exterior Euler resolution, for which \(\Omega^2_{\mathbf P}(-d)\) has no cohomology below degree five. The untwisted group in degree two is generated by the square of the Euler boundary. Its restriction is split by pairing with \(H^2\) and dividing by \(d\).
\par\noindent\(\bullet\)\enspace \(H^3(\Omega^1_{\mathbf P}|_X(-d))=0\) by the Euler sequence and intermediate line bundle vanishing on \(X\). The map from its degree four cohomology to \(H^4(\mathcal O_X(-d-1))^6\) is injective by the same sequence. The last boundary in \(\Delta\) is injective by line bundle vanishing on \(\mathbf P^5\). Hence the kernel of \(\Delta\) is precisely the ambient line. Before this last boundary its image is the kernel of multiplication by the six partials on \(H^4(\mathcal O_X(-2d))\). By adjunction and Serre duality this kernel is the dual of \(R(F)_m\), since \(F\in J\). Equivalently dualize the line bundle restriction sequences on projective space, where the pairing is coefficient extraction. These computations commute with reduction since the resulting quotient and the ambient line are free.
\par\noindent\(\bullet\)\enspace The fraction in \hyperref[eq:A1]{(A1)} vanishes exactly for \(M\in J\). Indeed the top Cech quotient is the indicated weight in the direct limit of \(S/(F_i^q : 0\le i\le5)\) with transition multiplication by \(\prod F_i\). Each transition is injective by taking colons one partial at a time, using regularity of the powers of the others. This description follows by clearing denominators in the localization complex. On the residue field \hyperref[eq:A1]{(A1)} therefore has full rank by the preceding dimension count. Over \(A\) it is an isomorphism onto the image of \(\Delta\) by reduction and Nakayama between free modules of the same rank.

Thus \(\rho\) identifies \(R(F)_m\) with primitive \(H^2(\Omega_X^2)\) using the specified projection. In characteristic zero this is \(\operatorname{gr}^2_{F_{\rm Hdg}}H^4_{\rm dR,prim}\) by the relative degeneration theorem of Deligne.

\subsection*{Theorem I.1. Relative ordered supertrace}\label{thm:I.1}

Let \(Q:E_1\to E_0\), \(P:E_0(-d)\to E_1\) be homogeneous polynomial matrices on sums of graded free modules with \(QP=PQ=FI\) in polynomial notation. Let \(D\) be the odd operator with upper right block \(Q\), lower left \(P\), even part first. Put \(E=\widetilde{\operatorname{coker}Q}\) and \(\operatorname{str}=\operatorname{tr}_{\rm even}-\operatorname{tr}_{\rm odd}\). Then
\[
 \boxed{\quad \operatorname{ch}_2(E)_{\rm prim}
    = \rho\!\left(-\frac{2}{d}\operatorname{str}
        (\partial_0D\,\partial_1D\,\cdots\,\partial_5D)\right).\quad}       \tag{A2}\label{eq:A2}
\]
The expression inside is an ordered product. It needs no extra factorial. Every trace monomial has degree \(3d-6\) by cancellation of shifts around the closed path. The six derivatives are in the variables only.

\textbf{Proof.} On \(D_+(F_i)\) let \(u_i=\partial_iD/F_i\). Then \(Du_i+u_iD=1\) already upstairs. On \(X\) this contracts the periodic complex and splits its images. In particular \(E=\operatorname{im}P\subset E_1(d)\) locally and globally, with the indicated twist. For homogeneous computations one may give the even and odd generators of original shifts \(a,b\) the weights \(a-d/2,b-d\), respectively. Then \(D\) has weight \(d/2\), \(u_i\) weight \(-d/2\), and the odd image has the grading of \(E\).

We can compute the conormal boundaries on the punctured cone, retaining homogeneous forms. Indeed the projection to \(X\) is an affine \(\mathbf G_m\) torsor, and pullback gives a map of the conormal sequences to the corresponding sequences for the cone inside punctured affine space. Taking the weight component is exact. At the last scalar term the weight component is exactly \(\mathcal O_X(-2d)\). Thus naturality gives the original composite. The same reasoning applies to the first boundary on the Atiyah class with endomorphism coefficients. This permits entrywise connections in free homogeneous frames.

On the odd image take local connections \(Du_i\,d\) by projection from the free module. On a section \(v\) in the image, \(Dv=0\). Their differences equal \((u_j-u_i)(dD)v\) on the cone of \(X\), since \(D\,dv=-(dD)v\). An ambient differential lift with values in the image is
\[
                        D u_i u_j(dD)|_E .
\]
Indeed \(Du_i u_j=u_j-u_i+u_i u_jD\) and \(D(dD)|_E=dF|_E\) as an ambient one-form times the identity. The alternating differential of this lift is \(dF\) times
\[
                         \chi_{ijk}=D u_i u_j u_k|_E .
\]
For this and the steps below, set \(U_I=u_{i_0}\cdots u_{i_{r-1}}\). Moving \(D\) across this word gives
\[
             \sum_q(-1)^q U_{I\setminus i_q}=DU_I-(-1)^r U_I D.            \tag{A3}\label{eq:A3}
\]
In the last computation the term with \(D^2\) vanishes on \(X\). A global sign choice for the Atiyah class drops out on squaring.

The two boundaries of \(\operatorname{tr}(\operatorname{At}^2)/2\) give \(\operatorname{tr}(\chi\smile\chi)\). Indeed for the lift \(B\) just constructed, \(\delta B=dF\,\chi\). The differential of \(B\smile B\) is \(dF\wedge(\chi\smile B+B\smile\chi)\), the second plus sign coming from commuting the one-forms. Taking the next boundary yields \(2\chi\smile\chi\) before the division by two.

To evaluate this cup square, splice the short exact image sequences of the split-local periodic complex. The successive connecting maps starting on \(1_E\) give the cocycles \(DU_I|_E\) with \(|I|=2,3,4,5\). Indeed at each step a lift is \(U_I|_E\), starting with \(u_i|_E\), and \hyperref[eq:A3]{(A3)} computes its differential. After two steps this gives \(\chi\), after four it gives its square, since connecting in \(\operatorname{Hom}(E,-)\) is Yoneda composition with the extension and the second two steps repeat the first with twist \(-d\). Thus the trace in degree four can be taken as the trace of \(DU_I\) on the entire odd summand for \(|I|=5\). Its image lies in \(E\), so the trace on the quotient is zero.

Lift this scalar trace to projective space using the same word. By \hyperref[eq:A3]{(A3)} the last differential is the odd trace of \(F U_{012345}-DU_{012345}D\). Cyclically moving the outer maps in the second trace changes the summand to even and gives \(F\operatorname{tr}_{\rm even}(U_{012345})\). Dividing by \(F\) gives \(-[\operatorname{str}(\partial_0D\cdots\partial_5D)/\prod F_i]\). Equation \hyperref[eq:A1]{(A1)} proves \hyperref[eq:A2]{(A2)}. All identities were computed on the given base. In particular the proof neither discards top nilpotent layers nor infers an equality of functions on a nonreduced parameter scheme from field points.

For a scalar Koszul operator \(D(f\mid g)=\sum_i(f_i\iota_i+g_i\lambda_i)\), with left wedge \(\lambda_i\) and contraction \(\iota_i\), the six-factor supertrace for three pairs equals
\[
                 \det\operatorname{Jac}(f_1,g_1,f_2,g_2,f_3,g_3).         \tag{A4}\label{eq:A4}
\]
A nonzero trace requires both operations on each exterior index. A missing index cancels in the supertrace and an unmatched index has zero diagonal. Reordering the six operators gives the permutation sign, since shorter terms vanish, and \(\prod_i\iota_i\lambda_i\) projects onto the empty subset. This proves \hyperref[eq:A4]{(A4)} and also gives zero for four pairs with commuting coefficient endomorphisms.

\subsection*{Theorem I.2. Bounded width and algebraic realization}\label{thm:I.2}

Suppose \(k\) is embedded in \(\mathbf C\) for comparison. Take a primitive class
\[
 \widehat\alpha\in H^4_{\rm dR}(Y/R)^{\nabla=0}\cap F^2_{\rm Hdg},
 \qquad \widehat\gamma=\operatorname{gr}^2\widehat\alpha .
\]
Use continuous Gauss-Manin differentiation. The associated graded carries a Higgs field. Horizontality refers to the full filtered cohomology. Require \(\alpha_0\) rational Betti of type \((2,2)\) with the cycle Tate normalization. Work over \(\mathbf C\) for comparison, or specify a comparison field and the field of definition required of the witnesses. A de Rham vector over \(k\) alone does not specify a rational Betti class. Projection to the middle symbol is injective on the pure type at the origin. Uniqueness of the formal horizontal solution then identifies full horizontal sections. This argument would lose an unspecified \(F^3_{\rm Hdg}\) term for general filtered inputs.

Define width as the number of rows of one square map. Charge a signed list the sum of these widths, including repetitions. The cap \(D_*\) bounds entries of both maps. All witnesses must be defined over the indicated base. For fixed positive integer \(c\) the following are equivalent.

\par\noindent 1. A difference of bundles on \(Y\) has primitive second de Rham character \(c\widehat\alpha\).
\par\noindent 2. Signed graded matrix factorizations over \(A_n\) with primitive second Hodge symbol \(c\widehat\gamma_n\) exist for arbitrarily large \(n\) with bounded total width.
\par\noindent 3. There is one such signed presentation over \(R\) with symbol \(c\widehat\gamma\).

Existence for some \(c\) is equivalent to rational algebraic realization. On the regular total space rational Riemann-Roch supplies a virtual class for a rational cycle, and the Chow Chern character gives the reverse implication. For a prescribed rational multiplier the matrix equivalence holds with that same multiplier. All bounds may depend on the family and the input.

\textbf{Proof.} Write \(K(D)=-2\operatorname{str}(\partial_0D\cdots\partial_5D)/d\). By \hyperref[thm:I.1]{Theorem I.1}, reduction of an \(R\)-presentation gives the required jets. Bundles on \(Y\) have horizontal characters by the absolute to relative de Rham map. The initial pure type and uniqueness of the horizontal lift therefore give the first assertion from the third.

To pass from a bundle to matrices, truncate its graded section module sufficiently high. By Serre vanishing its pieces are free over \(R\) and commute with reduction. Resolve over \(S\) by successively lifting homogeneous generators of the fibre syzygies. The kernels stay base flat. The fibre resolution has length at most six, so the lifted one terminates by graded Nakayama. Taking five syzygies over \(S/(F)\) lowers polynomial projective dimension to at most one, by the exact sequences with free hypersurface terms. A polynomial presentation of this syzygy has injective relation matrix \(Q\). Lift multiplication by \(F\) through \(Q\) to get \(P\). Injectivity gives the other product. The matrices are square after inverting \(F\), and sheafification changes the original class only by sign and twists of free terms. This proves the implication from the first assertion.

For the remaining implication take total width at most \(M\).

Use the bipartite graph of the two bases with each nonzero coefficient entry directed from its source to its target. Even without a prescribed degree cap, order the strongly connected components of this graph to make both maps block triangular. On the diagonal the products are still \(F I\), so each diagonal pair is balanced. The cokernel class is the sum of the diagonal classes by the exact sequences for triangular matrices, using injectivity of each diagonal \(Q\) over the polynomial ring. Every edge remaining on the diagonal belongs to a simple directed cycle of length at most \(2M\). Degrees around the cycle sum to its length times \(d/2\). Nonnegativity bounds each such degree by \(Md\). Discarding the off-diagonal extensions therefore gives the width-only version with \(D_*=Md\).

Give each vertex of \(E_0=\bigoplus S(-a_i)\), \(E_1=\bigoplus S(-b_j)\) its shift minus zero or \(d/2\), respectively. In the preceding cycle argument the arrow runs from source to target. Its degree is \(d/2\) plus source weight minus target weight. Retain all nonzero arrows, including nilpotent ones. At a prescribed cap skip triangular reduction if desired. Set the least shift of each undirected component to zero by a common twist. Its two sizes agree by reduction and inversion of \(F\), and all shifts now lie in \([0,(2M-1)(d+D_*)]\) when \(M>0\). Twisting preserves the trace polynomial.

Enumerate the finitely many widths, signs and shifts. Use variables for monomial coefficients in degrees \(b_j-a_i\) and \(d+a_i-b_j\), zero outside \([0,D_*]\). Impose both products. For a lift \(\Gamma\in S_m\) of the symbol in residue coordinates impose
\[
 K(D^+)-K(D^-)-c\Gamma=\sum_{i=0}^5 W_i F_i,\qquad W_i\in S_{2d-5}.
\]
Here each sign denotes a direct sum. This is one finite union of affine schemes over the complete DVR. The witnesses \(W_i\) express exactly membership in the homogeneous Jacobian ideal. Greenberg [Gr, Theorem 1 and Corollary 2] gives an \(R\)-point from points modulo arbitrarily high powers. Even agreement modulo any fixed power can be imposed on a sufficiently deep point. This requires neither compatible jets nor lifting a chosen jet at its full precision.

\textbf{Multiplier lemma.} If the multipliers vary in \(\mathbf Q^\times\) and the widths stay bounded, use the normalized finite schemes without the symbol equation. Their closed fibres have finitely many connected components geometrically. The universal bundles have constant topological character on each by homotopy along paths. When the target is nonzero its initial symbol is nonzero, so only finitely many multipliers occur. One recurs cofinally. A zero target has the empty witness. Clearing a fixed denominator by direct sums charges the resulting width.

\subsection*{Formal existence and denominators}

The argument of [BEK, Theorem 1.2 and Remark 1.3] starts with \(\xi_0\in K_0(Y_0)_{\mathbf Q}\) and requires the horizontal lifts of \textbf{all} its even character components to lie in their respective filtration steps. Given an algebraic codimension-two class one can choose the pure character by rational Riemann-Roch on the regular fibre. The theorem assumes even Chow-Kunneth idempotents on the generic fibre. For the complete intersections here take \(H^{4-i}\times H^i/\deg Y\) for \(i\ne2,\ 0\le i\le4\), and the diagonal minus their sum in degree four. Weak Lefschetz and duality justify this. For a general Calabi-Yau these projectors require justification. BEK also gives the version for \(k\) algebraic over \(\mathbf Q\) without this assumption.

BEK calls our \(Y_0\) its \(X_1\). The output lies in
\[
       (\varprojlim K_0(Y_n))\otimes\mathbf Q
\]
and agrees in \textbf{special-fibre character}. It can be cleared once. Equality to the specified special \(K_0\) element is stronger and is available in Remark 1.3 under the field restriction. No bound on generators, regularity, degrees of representatives of rational equivalences, or number of direct summands follows.

For clarity, on this nilpotent tower the natural map
\[
 (\varprojlim K_0(Y_n))\otimes\mathbf Q\longrightarrow
 \varprojlim (K_0(Y_n)\otimes\mathbf Q)
\]
is surjective.

Write \(V_i=K_i(Y_n,Y_{n-1})\) for homotopy fibre groups. These are rational vector spaces. Affine nilpotent relative K-theory over a rational algebra is uniquely divisible by Weibel [We], mod \(p\) K-theory, with affine nonpositive relative groups zero by nil invariance. Pass to schemes by Zariski descent for nonconnective K-theory on a finite affine cover with affine intersections. Multiplication by each positive integer is an equivalence on each relative spectrum and remains so after descent. In the sequence
\[
 V_0\longrightarrow K_0(Y_n)\longrightarrow K_0(Y_{n-1})
       \longrightarrow V_{-1}
\]
an integral lift of the preceding rationalized term has zero obstruction if the rational lift exists, since \(V_{-1}\) is torsion-free. Choose an integral preimage. Its discrepancy with the desired rational term is in the image of \(V_0\otimes\mathbf Q=V_0\), so an integral correction suffices. Start by clearing the denominator at level zero and apply this at every step. This parallels BEK, Claim 5.4. It proves surjectivity, with no bound on the cost of the corrections. It gives no control of disconnected lists of witnesses, and makes no claim about arbitrary quotient systems or mixed characteristic.

The relative character of a compatible system is horizontal in the limit. Indeed its absolute Chern class gives zero connection after passing from order \(n+1\) to \(n\), or one can use the horizontal comparison of [BEK]. Stabilizing each finite witness gives no uniform width. Conversely a single jet with the right symbol already supplies a rational cycle on the special fibre. \hyperref[thm:I.2]{Theorem I.2} makes no assertion that an arbitrary initial Hodge vector has such a cycle.

\subsection*{Proposition I.3. Entry bounds and the rational quotient}\label{thm:I.3}

The boundedness criterion is equivalent over \(\mathbf C\) to bounded total rank and a common upper bound on the Castelnuovo-Mumford regularities of the special bundles and their duals, with a signed bundle witness at arbitrarily deep orders. The regularities refer to pushforward to projective space. See \hyperref[thm:I.5]{Proposition I.5} for the proof of this formulation. At the cost of a change in width one may always arrange \(D_*\le 3d-5\), hence \(D_*\le13\).

\textbf{Proof of the cap.}

There is an independent upper bound on entry degree \textbf{if width can change}. At each order truncate sufficiently far to get a linear polynomial resolution of length at most five. Indeed coordinate Koszul exactness after taking sufficiently positive twists kills the Tor groups off the linear strand, with injectivity at the top. Lift the linear resolution by flatness. The higher homotopies of multiplication by \(F\) raise homological index by \(2j-1\) and internal degree by \(jd\). The first exists since \(F\) annihilates the module, and the subsequent obstructions are cycles in positive resolution degree by the previous square identities. Lift on free generators. Only \(j\le3\) can occur. Folding by parity gives entry degrees \(1+j(d-2)\) for \(0\le j\le3\). The repeated resolution over the hypersurface computes the sixth syzygy up to twist, since the first homotopy identifies adjacent copies of the only two polynomial Tor groups. Thus \(D_*\le13\) on the sextic at possibly very large width. This concerns replacement of a class. A particular minimal pair can contain nonunit degree-zero entries.

More explicitly, if \(L_\bullet\) is the linear resolution and \(s_0\) its differential, choose \(s_j\) with
\[
 \sum_{u+v=j}s_u s_v=\begin{cases}F I&j=1,\\0&j\ne1.\end{cases}
\]
For \(j>1\), associativity makes the sum with \(u,v>0\) a chain map of positive homological degree, hence null homotopic by acyclicity and freeness. Over the hypersurface the degree \(i\) term of the resulting resolution is \(\bigoplus_{q\ge0}L_{i-2q}(-qd)\) reduced modulo \(F\), with \(s_j\) going from copy \(q\) to \(q-j\). Filtering by copies first gives homology in rows zero and one of each copy, namely the module and its twist by \(-d\) by the two-term resolution of \(S/(F)\). The homotopy \(s_1\) induces the identity between the adjacent copies by lifting a degree-zero generator and applying \(s_0s_1=F\) there. Only the desired module survives. The periodic part gives the stated replacement after sheafification, up to twists and ambient terms.

\textbf{Restriction lemma.}

Assume \(H^1(O_X)=H^2(O_X)=H^2(\Omega^1_{X/k})=0\), where \(X=Y_0\). These vanishings follow from weak Lefschetz and Hodge decomposition for the smooth complete intersections in characteristic zero. For two compatible systems in \(\varprojlim K_0(Y_n)_{\mathbf Q}\) with the \textbf{same closed-fibre class modulo} \(B_H+F^3_{\rm supp}\) rationally, their classes agree in that rational quotient at every order.

\textbf{Proof.} Subtract a fixed ambient lift from the difference. Its special value is supported in codimension at least three in the group sense. The special rank and first two Chow characters vanish. Use the natural pro-isomorphism of [BEK, Theorem 6.2 and (6.12)] on \(Y\) and on opens, retaining rank separately. Their thickened \(CH^r\) here means \(H^r(X,\mathcal K^M_{r,Y_n})\). Ordinary cycles on the reduction would lose the infinitesimal information. By BEK (2.8) successive kernels in these groups for \(r=1,2\) are images of \(H^r(X,\Omega^{r-1}_{X/\mathbf Q})\). The absolute group for \(r=2\) vanishes by the exact differential sequence with left term \(O_X\otimes_k\Omega^1_{k/\mathbf Q}\) and the two degree-two vanishings. Thus both low characters of the difference vanish on the entire tower.

Choose three sufficiently high hypersurfaces containing the finite union of the special supports and meeting in codimension at least three on \(X\). Successively avoid the components outside the fixed base set by generation of its twisted ideal. Lift their equations over \(R\). On the complement \(U\) of their common zero locus, \(U_0\) is covered by three affines with affine intersections. All special characters vanish there by the support assumption. For \(r\ge3\) the coherent or quasi-coherent differential sheaf in (2.8) has zero \(H^r\) on this open by the cover. Thus all the thickened characters vanish on \(U\). Apply the pro-isomorphism on this \textbf{fixed} open and take inverse limits. The compatible difference restricts to zero in each \(K_0(U_n)_{\mathbf Q}\). Localization for perfect complexes gives the assertion. This use of a pro-isomorphism does not require a levelwise inverse.

Consequently, for a given BEK tower here the extra rational quotient constraint on a bounded solution can be expressed as matching its \textbf{special Chow class} modulo \(H^2\), provided the resulting witnesses come from an actual compatible family. If bounded but unrelated jets all match that special Chow class, ordinary Greenberg on the presentation scheme approximates one sufficiently deep point \textbf{modulo \(e\)}, preserving that particular special presentation and hence the Chow class. This also gives the converse with arbitrarily deep witnesses. For this step keep the special twists or justify normalization modulo the quotient. On the Picard rank one special fibre multiplication of a class by a line twist changes its second Chow character only by ambient terms. The lemma neither identifies special Chow with cohomology nor proves an integral statement or an assertion for every unrelated finite jet. In particular the Hodge input alone selects no preferred homologically trivial summand.

\subsection*{Theorem I.4. Lower bounds before quotienting by support}\label{thm:I.4}

Let \(b(M,D_*)=2M^2\binom{D_*+6}{6}\). For very general sums of \(L\) point differences on a smooth complex sextic or \(L\) line differences in a covering family on a smooth complex quartic, representation modulo \(B_H\) at cost \((M,D_*)\) forces respectively \(4L\le b(M,D_*)\) or \(2L\le b(M,D_*)\). All these differences vanish modulo \(F^3_{\rm supp}\). Rational coefficients on a bounded list are allowed.

\textbf{Proof.} For fixed shifts the two matrices have at most \(b(M,D_*)\) scalar coefficients by counting monomials of degree at most \(D_*\). Adding widths preserves this upper bound. Their universal sheafified cokernels are locally free by the contraction in \hyperref[thm:I.1]{Theorem I.1}. There are only countably many shifts, rational weights and ambient corrections. On the regular fibre rational Riemann-Roch identifies the support filtration with Chow codimension. In particular the top step includes the degree summand.

Here is the form of the Mumford and Roitman argument needed for this parameter count. It also explains why passing to rational coefficients or using a virtual bundle family causes no problem. For background on the zero cycle result see Roitman's theorem as discussed by Martin.

Let \(U\) be smooth irreducible projective, \(X\) smooth projective of dimension four, and \(\Gamma\) a codimension \(c\) rational correspondence on \(U\times X\). For \(\alpha\in H^{4-c+q,4-c}(X)\), its action
\[
 \Gamma^*\alpha=(p_U)_*([\Gamma]\cup p_X^*\alpha)\in H^{q,0}(U)
\]
is a holomorphic \(q\)-form. Suppose that for a very general \(u\) the Chow class \(\Gamma_u\) can be obtained from one of countably many algebraic families on parameter spaces of dimension at most \(b\). Then for each specified \(\alpha\) the contraction map of this form on the tangent space has rank at most \(b\) at a general point, for \(q>0\). We use families given by Chow characters of vector bundles and fixed cycles.

To prove this, stratify the parameter spaces into smooth locally closed pieces \(V\). Choose a countable algebraically closed subfield of \(\mathbf C\) over which all the varieties, cycles and families in the assertion are defined. Take \(u\) generic over it. If a match exists at \(v\in V\), take the closure of \((u,v)\) over that field in \(U\times V\). It dominates \(U\). Over its function field the two Chow classes agree rationally. Indeed the equality after embedding the function field in \(\mathbf C\) uses finitely many data and spreads out over a nonempty finite type scheme over the function field. Shrink to a smooth model and specialize to a closed point there, then push down from its finite residue extension and divide by the degree. This uses compatibility of restriction and specialization with rational equivalence. Equivalently it proves injectivity of extension of fields on Chow groups with rational coefficients in this situation.

Take a smooth projective compactification of \(V\) after resolving its boundary and a smooth projective resolution \(W\) of the closure of the correspondence of parameters in the product with this compactification. Write \(a:W\to U\), \(b':W\to\bar V\). Extend the cycle on \(V\times X\) by closure. The difference of the pulled back cycles on \(W\times X\) restricts to zero on the generic fibre and hence, by localization, is represented over a proper closed subset of \(W\). Such a cycle acts by zero into \(H^{q,0}(W)\). For each component resolve its image in \(W\), of codimension \(t>0\), and take the strict transform of the cycle over the dense smooth open of that image and its closure. The pushforward to \(W\) shifts bidegree by \((t,t)\) and would have to start in bidegree \((q-t,-t)\). Thus
\[
 a^*(\Gamma^*\alpha)=(b')^*(\bar\Gamma_V^*\alpha).
\]
The projection formula gives this compatibility of action with pullback. The right side has contraction rank at most \(\dim V\), and \(da\) is generically surjective in characteristic zero. Pullback under a surjective linear map preserves contraction rank. This proves the claim, including for families never assumed to parametrize effective cycles.

Now let \(X\) be \textbf{any} smooth complex sextic fourfold. Adjunction gives \(K_X=\mathcal O_X\) and \(h^{4,0}=1\). Choose a nonzero volume form \(\omega\), fix \(o\in X\), and on \(U=X^L\) use the sum of the point graphs minus \(L\) constant graphs at \(o\). Each fibre is the fourth Chow character of
\[
 \xi=\sum_{j=1}^L([\mathcal O_{p_j}]-[\mathcal O_o])\ \in\ker(\mathrm{ch}_{\rm coh}).
\]
The pulled back form is \(\sum_j\operatorname{pr}_j^*\omega\). Its contraction has rank \(4L\) since each volume form has zero contraction kernel on its own summand. A bounded matrix representation would give a match with the fourth Chow character of a universal bundle plus a fixed ambient correction. It would force \(4L\le b(M,D)\). Taking \(L\) larger proves the assertion. With \(D=6M\) the same proof rules out a uniform width with arbitrary entry degrees. One may take a single sequence all of whose finite prefixes are generic over the chosen countable field. Adding fixed classes, even ones depending on \(L\), changes no positive degree trace.

For a smooth complex quartic, \(K_X=\mathcal O_X(-2)\), so \(h^{4,0}=0\). It is Fano and hence rationally connected by Kollár, Miyaoka and Mori. Rational chains identify points in the Chow group, giving \(CH_0(X)=\mathbf Z\). Its rational top step is ambient. This eliminates precisely the zero cycle obstruction.

\subsubsection*{Line differences on complex quartics}

Lines cover any smooth quartic fourfold geometrically. At a point their directions in \(\mathbf P^4\) satisfy at most four homogeneous conditions of degrees \(1,2,3,4\), with a nonempty common zero. Take a component of the reduced line scheme whose universal line dominates \(X\). At a general incident pair in characteristic zero, generic smoothness implies that infinitesimal variations of the line surject onto the normal space at the point. These variations come from sections of \(N_{\ell/X}\). This bundle has rank three and degree zero, by the sequence from \(\mathcal O_\ell(1)^4\) to \(\mathcal O_\ell(4)\). Three sections independent at one point are a frame everywhere by their determinant. Thus \(N_{\ell/X}\) is trivial, \(H^1(N_{\ell/X})=0\), and the line scheme is smooth of dimension three there. In particular these general lines also lift along any successive infinitesimal deformation of the hypersurface, by the normal sequence on sections.

Resolve the component to a smooth projective threefold \(V\). For the pulled back universal line write \(b:I\to V\) for the projective line bundle and \(a:I\to X\) for evaluation. It is generically finite and dominant. Take nonzero \(\alpha\in H^{3,1}(X)\). Such classes exist since \(\Omega^3_X=T_X(-2)\) and the twisted normal sequence injects \(H^0(\mathcal O_X(2))\) into \(H^1(T_X(-2))\) by the Euler sequence. Also \(H\alpha=0\) by weak Lefschetz and duality in degree six. Then
\[
 \beta=b_*a^*\alpha\in H^{2,0}(V)
\]
is nonzero. Otherwise the projective bundle formula with relative class \(a^*H\) would give \(a^*\alpha=b^*\gamma\). Multiplication by \(a^*H\) gives zero, so \(\gamma=0\) by the same formula, contradicting injectivity of \(a^*\) by the degree formula.

Use the third Chow character of the sum of \(L\) variable line sheaves minus fixed lines on \(V^L\). Its action gives \(\sum_j\operatorname{pr}_j^*\beta\), of contraction rank \(2L\) generically since a nonzero alternating two-form on a three-space has rank two. We get \(2L\le b(M,D)\) for a very general representable tuple. Line differences also have zero cohomological character, by degree and the common Hilbert polynomial, or by connected variation in the family. This explains why the vanishing of the top obstruction alone gives no general unfiltered quartic bound.

\subsubsection*{A compatible system of point differences}

For comparison, the following quantitative variant of [BEK, Appendix B] applies even to a \textbf{constant} sextic. Work over \(\mathbf C\) with a smooth sextic \(X\) defined over \(\overline{\mathbf Q}\) and a fixed algebraic class over that field. One may use the Fermat member and a nonzero primitive class. Add the following compatible sum of point differences. At step \(n\ge1\) use \(L_n\) fresh quadruples \((a,b,c,d)\) of algebraically independent complex numbers, independent across all steps. On an etale coordinate chart over \(\overline{\mathbf Q}\) use the sections with coordinates
\[
             (a e^n,b,c,d),\qquad(0,b,c,d).
\]
Translate the first coordinate so that the image contains an open piece of its zero hyperplane. Choose the same lift of the central point in both sections and lift formally by etaleness. Each difference vanishes modulo \(e^n\) exactly. The sum through step \(n\) defines a compatible sequence, unchanged modulo \(F^3_{\rm supp}\).

Use the component of the \textbf{absolute} fourth character in \(H^4(X,O_X)\otimes\Omega^4_{\mathbf C/\overline{\mathbf Q}}\otimes A_n\) obtained by setting \(de=0\). Pair the first factor with a volume form \(\omega\) over \(\overline{\mathbf Q}\). For a section this gives the pullback of \(\omega\). Indeed spread the coordinates to a smooth parameter chart and use the graph correspondence there. The degree-four leading character of the graph is its cycle, and pushforward of its product with the volume form is pullback by the section. Pull the identity to the Artin base, using the flat graph for derived base change. Equivalently pull back the diagonal identity on \(X\times X\) with the second differential taken only in the parameter variables. The coefficient of \(e^n\) on the fresh variables is a sum of \(L_n\) nonzero disjoint multiples of \(da\wedge db\wedge dc\wedge dd\). The multipliers are the local coefficients of \(\omega\) at the central points. Older terms use disjoint variables. Contraction rank is at least \(4L_n\) by restricting to the new derivations of a transcendence basis.

A width \(M\) signed presentation modulo ambient has, after triangular reduction, at most
\[
 (n+1)b(M,6M)=(n+1)2M^2\binom{6M+6}{6}
\]
complex scalar coefficients. Its character descends to the field generated by those coefficients over \(\overline{\mathbf Q}\). Hence its form uses at most that many independent differentials. Discrete shifts and rational coefficients cost none and the ambient terms contribute zero. Taking \(L_n=\lfloor(n+1)b(n,6n)/4\rfloor+1\) forces \(M>n\). Faster lower bounds follow by increasing \(L_n\). This measures a deliberately specified \textbf{full} \(K_0/B_H\) system. It uses no failure of algebraicity of the horizontal character. The construction disappears in the codimension two quotient.

\subsection*{An unplanted horizontal jet of sharp cost (4, 3)}

Here is an instance using only a sparse family and its invariant differential equation. Use \(k=\mathbf Q(i)\), \(a=e+e^2\), \(x=x_0,\ y=x_4,\ M_x=\prod x_j\) and
\[
 F=\sum_{j=0}^5 x_j^6-2a x^3y^3,\qquad
 \eta=\operatorname{Res}(M_x^2\Omega/F^3),\qquad
 \widehat\alpha=i\,c(a)\eta,\quad c(0)=1 .
\]
There is no input bundle, surface, ideal, syzygy, or proposed \(K\)-class. The test is deliberately symmetric. Smoothness follows from the central Fermat fibre and properness. The infinitesimal mixed monomial survives the Fermat Jacobian ideal, so the variation is nontrivial. In the full Fermat diagonal notation the positive character \((3,3,3,3,3,3)\) has only one residue line. Restriction to the symmetry preserving the mixed term can only add its translate by 3 at \(x,y\), which has zeros and gives no primitive Fermat residue. Thus the selected line stays pure. Independently,
\[
 y^5F_x+a x^2y^3F_y=6(1-a^2)x^5y^5,\qquad
 \partial_x y^5+\partial_y(a x^2y^3)=3a x^2y^2 .
\]
Pole-four reduction of \(\partial_a\eta\) divides the divergence by three and gives \(\nabla_a\eta=a\eta/(1-a^2)\). Hence \(c=\sqrt{1-a^2}\) on the unit branch. This defines the target independently of the search. A rational generator of the Hodge line is only specified up to rational scale. The witness below verifies the rational Betti normalization of this choice.

\textbf{Solution.} The mixed term singles out a pair. Complete it to \((0,4),(1,2),(3,5)\). For a pair \(u,v\) with cross coefficient \(-2s\), solve \(r+r'=2s,\ rr'=1\). This gives \(f=u^3-rv^3,\ g=u^3-r'v^3,\ r=s+i\sqrt{1-s^2}\). Take \(D=\sum(f_j\iota_j+g_j\lambda_j)\) with \(\lambda_j\) exterior multiplication. The exterior relations give both products. The ordered derivative supertrace is the determinant of the six differentials in interleaved order, since only words using each contraction and each wedge once survive. Each binary determinant is \(18i\sqrt{1-s^2}\,u^2v^2\). The variable permutation is odd. Thus the negative slot gives exactly \(1944\,i\,c\,M_x^2\) under \(K=-\operatorname{str}/3\). This also proves rationality by comparison on the Fermat fibre. The three cubic cuts there are regular, and the even syzygy has their class up to ambient terms and twist. Their primitive square is \(27(27-54+36)-27^2/6=243/2\).

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrr@{}}
\toprule
Order & Coefficients of \(c(e)\), constant first & Minimum total width & Minimum entry cap & Regularity of displayed cokernel \\
\midrule
1 & \(1,0\) & 4 & 3 & 2 \\
2 & \(1,0,-1/2\) & 4 & 3 & 2 \\
3 & \(1,0,-1/2,-1\) & 4 & 3 & 2 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

\textbf{Lower bounds.} Any nonzero primitive character needs a block with nonzero primitive character after reduction. The two cokernel ranks sum to the width by localization at the prime \((F_0)\). If either is zero or one its primitive character vanishes by Picard rank one and the bundle property, and the paired character is its negative by the split-local exact sequence. Hence width at least four. Both maps of degree at most two cannot multiply to a sextic. The realized presentation \(O(-3)^4\to O^4\) has regularity two for its cokernel by its minimal polynomial resolution. The width and degree bounds are sharp at every order for multiplier 1944, also when minimizing over rational multiples. No twist-independent minimum for regularity is claimed.

The denominator matters even here. The primitive square for the input is \(1/31104\). An integral virtual bundle on the sextic has primitive second character the primitive projection of an integral class, since the first Chern squares are ambient. Six times its primitive square is integral. A multiplier must therefore be divisible by 72. This necessary test does not prove that 72 suffices. The target monomial is nonzero on the fibre, so a pure highest-layer change survives in the free Jacobian piece. The example depends on the symmetry of the pencil.

\textbf{Negative test with a delayed failure.} Change the family to \(F-e^3 M_x\) keeping the initial class and taking its unique horizontal continuation. The first two jets are identical. Pair with the moving filtration-three test \(\operatorname{Res}(M_x\Omega/F^2)\) using the changed denominator. In a flat frame the first difference at order three is the transverse period derivative at Fermat. Only the derivative of the test contributes, giving \(2i\langle\eta_0,\eta_0\rangle\ne0\). Equivalently the Jacobian product is \(2i M_x^4\), a nonzero multiple of the socle in \(k[x_j]/(x_j^5)\). Terms involving the original motion times the change have order at least four. Thus the changed horizontal continuation leaves \(F^2\) at order three. The altered input fails the Hodge hypothesis and is no counterexample to BEK.

\subsection*{Proposition I.5. Framed bundles on a polarized fourfold}\label{thm:I.5}

For a smooth projective fourfold over \(\mathbf C[[e]]\) with a fixed relatively very ample bundle and a horizontal input as in \hyperref[thm:I.2]{Theorem I.2}, prescribe the full second character. Realization by a difference of bundles is equivalent to the rank and regularity condition in \hyperref[thm:I.3]{Proposition I.3}, and to existence at arbitrarily deep orders of signed locally split images \(\mathcal O(-a)^p\to\mathcal O(b)^q\) with bounded total frame sizes and absolute twists and the correct closed-fibre character. The same argument works with primitive projection on the hypersurfaces.

\textbf{Proof.} Restriction gives bounded rank and regularity. For the reverse direction combine terms of the same sign into direct sums. A sufficiently large fixed twist on each side gives generation with \(H^1=0\) on the closed fibre. For a rank \(r\) generated bundle on a fourfold, \(r+4\) general sections suffice. At a point, rank failure in the space of choices has codimension five. Lift the sections successively using \(H^1=0\) in the \(e\)-adic layers. Nakayama gives the surjections and dualizing one gives the split-local inclusion for the framed condition. Regularity on an Artin thickening for a flat bundle also follows in the vanishing direction from its successive fibre layers. One-sided regularity without twist, rank or polynomial control is inadequate. A large positive twist can make regularity arbitrarily negative.

For the framed condition the entries can be taken at fixed sufficiently large twists by enlarging \(a,b\) with homogeneous generators of \(O(1)\). Sections and the equations for minors then commute with base change by relative Serre vanishing. Impose the vanishing of larger minors and remove the proper projection of the common zero set of the required minors. This is finite type over \(R\) with a universal subbundle. On its closed fibre the allowed topological character picks out a union of connected components by constancy in families. Remove the other closed components from the total scheme. Greenberg gives the required bundle difference. This proof avoids imposing Chow equivalence as a finite set of polynomial equations. Over smaller fields the corresponding geometric condition needs descent or explicit residue equations. A point over a finite extension requires transfer and possible enlargement of the multiplier.

\section*{Part II. Low degree surfaces on the Guillera sextic}

Put \(M=x_0\cdots x_5\), \(F_s=\sum x_i^6-sM\) and \(X_s=V(F_s)\), using the product coefficient to index fibres. Thus the usual pencil parameter is \(\psi=s/6\). Let \(G_D=\ker(\mu_6^6\to\mu_6)/\mu_6\), with product map in the numerator. We first treat effective degree without any equivariance assumption.

\subsection*{Theorem II.1. The lower bound}\label{thm:II.1}

For rational \(s\in10+25\mathbf Z_5\), every complex integral surface in \(X_s\) has degree at least five.

\subsubsection*{Reduction and projection}

We first set \(s=10\). Suppose an integral surface of degree \(\delta\le4\) exists.
One may take it over a number field. For its Hilbert polynomial
use the geometrically integral locus of the Hilbert scheme in the
fixed sextic, and take a closed point over \(\overline{\mathbb Q}\).
Pass to a finite extension of the 5-adics with valuation ring
\(\mathcal O\), normalizing \(\nu(5)=1\), and take its flat projective
closure. Enlarge the residue field when necessary and argue
geometrically there. Every component of the special support has
dimension two by the dimension theorem for a principal special
fiber of an integral flat scheme over this DVR. The top cycle has
degree \(\delta\).

Every such reduced component is a plane. In fact on the special
sextic \(\sum x_i^6=0\), the tangent linear form
\(\sum P_i^5 x_i\) at any smooth point \(P\) of the component
vanishes on it to order at least five at \(P\). Expand in an
affine chart using the fifth power Frobenius. If the linear form
does not contain the component, intersect also with a general
hyperplane through \(P\). The section is smooth there and meets the
linear form properly, giving local length at least five, impossible
by degree. Thus the span of the component is totally isotropic for
\(\sum u_i^5 v_i\), by semilinearity in \(u\) and linearity in
\(v\). Such a vector space has dimension at most three. This proves
the assertion.

Choose a linear projection to three coordinates \(y=(y_1,y_2,y_3)\)
that is invertible on every residual plane, and complete to coordinates
\((y,u)\) with three normal coordinates \(u\). Lift the coordinate
change integrally. The center misses the entire family by properness.
On the affine cones the homogeneous coordinate algebra is finite over
\(\mathcal O[y]\). Indeed the quotient by \(y\) vanishes in high
degrees by reduction and Nakayama, so low degrees generate. Use
the homogeneous ideal of the flat closure, or the contracted generic
ideal, which gives the same projective scheme. The generic projection
has degree \(\delta\) by linear sections, and is separable.

At the generic \(y\) let \(u^{(j)}\) be the \(\delta\) branches,
with the Gauss valuation on the field of rational functions in \(y\)
extended to a splitting field. They are integral for this valuation.
Use three independent indeterminates \(\xi\) and form
\[
             \Phi(T,\xi)=\prod_{j=1}^\delta(T-\xi\cdot u^{(j)}).
\]
It has coefficients in \(\mathcal O[y,\xi]\) by integrality and
normality of the polynomial ring. The coefficient of
\(T^{\delta-i}\) is homogeneous of degree \(i\) in \(y\) and in
\(\xi\), by scaling. Each residual branch is one of the linear
graphs \(u=L_P y\) of the residual planes. Each plane occurs.
For instance, localize the finite cone algebra over the Gauss DVR
and take its integral closure in the splitting field. Lying over
gives a prime above each plane at generic \(y\). The extensions
of the valuation to the normal splitting field are conjugate,
so all appear for the fixed valuation by varying the branch.
Write \(m_P\) for the number of branches reducing to \(P\).
Only their positivity and \(\sum m_P=\delta\) will be needed.

\subsubsection*{A divided sextic intrinsic to a plane}

For a plane \(P\) lift its graph to \(u=\widetilde L_P y\) so
that the coefficients of all nine \(y_i^5y_j\) in the restricted
sextic vanish exactly. This is possible by Hensel lifting. The
three normal derivatives modulo the maximal ideal are independent
linear combinations \(G_i\) of the \(y_j^5\), since the annihilator
of \(P^{(5)}\) is precisely \(P\) and the chosen normal space is
complementary. Varying the nine graph coefficients gives the
invertible linearization \(\sum G_i\,\delta u_i\) on those nine
monomials. All remaining coefficients are divisible by 5, even
in a ramified extension, by the multinomial coefficients and the
factor 10. Divide the restricted sextic by 5 and reduce. Write the result as \(W_P\), and also
use its image in
\[
                  T_P=k[y_1,y_2,y_3]/(y_1^5,y_2^5,y_3^5),
\]
where \(k\) now denotes the geometric residue field.

The class in \(T_P\) can be computed with arbitrary lifts of the
six coordinate forms by discarding the nine terms before division.
Indeed the other coefficients divided by 5 are integral polynomial
expressions in the entries. To change frame one can first use the
normalized lift above, whose entire sextic is divisible by 5,
then substitute the new frame and divide. Reduction transforms the
truncated ideal into itself by Frobenius. This proves covariance
as well as independence of the lifts.

\subsubsection*{A bound for denominators, including collisions}

Fix \(P\), let \(m=m_P\), and subtract its lifted graph from \textbf{all}
branches, writing the differences as \(b_j\). Use the resulting
translated \(\Phi\). The \(m\) branches of this cluster have positive
valuation. Define
\[
 D_P(\xi,y)=\prod_{Q\ne P}
       \big(-\xi\cdot (L_Q-L_P)y\big)^{m_Q}.
\]
Its content as a polynomial in \(\xi\) is, up to a unit,
\[
 H_P(y)=\prod_{\substack{Q\ne P\\P\cap Q\ {\rm a\ line}}}
                  \ell_{PQ}(y)^{m_Q},
\]
where \(\ell_{PQ}\) cuts the line out on \(P\). This follows from
Gauss's lemma. The entries of \((L_Q-L_P)y\) have a common
factor exactly in rank one. In particular \(\deg H_P\le\delta-m\).

Suppose all the \(m\) differences have valuation at least
\(\mu>0\), and divide them by an element \(\pi_\mu\) of valuation
\(\mu\) before reduction, obtaining vectors \(v_j\). One can take
the element from a ramified constant extension since these valuations
are rational. For \(1\le i\le m\) extract the coefficient of
\(T^{m-i}\) of the translated polynomial, divide by
\(\pi_\mu^i\), and reduce. Its value is
\[
          (-1)^i D_P(\xi,y)\ e_i(\xi\cdot v_1,\ldots,\xi\cdot v_m).
                                                        \tag{B1}\label{eq:B1}
\]
Here \(e_i\) is elementary symmetric. Every other contribution
selects more than \(i\) small factors and disappears. In particular
\hyperref[eq:B1]{(B1)} is polynomial, of \(y\)-degree \(\delta-m+i\). This conclusion
uses the Gauss valuation, so a lower bound on a polynomial's
valuation bounds every coefficient. Dividing by \(D_P\) first
over \(k(y)\) shows that the coefficients of \(e_i\) belong to
\(k(y)\), even if the \(v_j\) separately lie in a residue extension.
For example perform polynomial division in \(\xi\) with a fixed
monomial order, which is unchanged by field extension. By primitivity
of \(D_P/H_P\) we conclude
\[
               H_P e_i\ \text{is polynomial of }y\text{-degree}\
                       \deg H_P+i\le\delta.              \tag{B2}\label{eq:B2}
\]
In fact the differences in this cluster all have valuation at least
\textbf{one}. Otherwise take the minimum \(\mu<1\). Taylor expansion at
the normalized lift gives \(\sum G_l v_{jl}=0\) for every \(j\),
since the constant term is divisible by 5 and higher terms have
valuation greater than \(\mu\). Hence the derivation
\(\sum G_l\partial_{\xi_l}\) kills each \(H_P e_i\).
There is no syzygy among the \(G_l\) with polynomial coefficients
of \(y\)-degree at most four. After an invertible constant change
these are fifth powers, and two distinct fifth powers have no common
multiple of degree below ten. By \hyperref[eq:B2]{(B2)} every \(\xi\)-partial therefore
vanishes. Its original polynomial is homogeneous of positive
\(\xi\)-degree \(i\le4\) in characteristic five, so is zero.
Vanishing of all elementary symmetric functions forces every
\(\xi\cdot v_j=0\), contradicting the minimum. This deals in particular
with fractional orders of separation of colliding branches.

Now take \(\pi_\mu=5\). Expansion one order farther gives
\(\sum G_l v_{jl}=-W_P\) in the residue function field, using
the actual normalized polynomial representative. Equation \hyperref[eq:B2]{(B2)}
for \(i=1\) makes \(H_P\sum_j v_j\) polynomial. Summing and
reducing in \(T_P\), where \(m\) is a unit, gives the key condition
\[
                              H_P W_P=0 .                \tag{B3}\label{eq:B3}
\]
\subsubsection*{Finite certificate for (B3)}

In a chart given by three independent original coordinates the plane
matrix is \(\binom{I}{C}\), with
\((C^{(5)})^t C=-I\). Applying Frobenius and using invertibility
gives \(C^{(25)}=C\). In particular \textbf{all} the planes and their
lines of intersection are defined over \(\mathbf F_{25}\).
Use \(i^2=2\) over \(\mathbf F_5\). For rows \(b\) of \(C\), the
formula for each surviving coefficient is
\[
 (W_P)_\alpha=
 \frac{144}{\prod\alpha_j!}\sum_b b^\alpha
 -2[y^\alpha]\big(y_1y_2y_3\prod_b(b\cdot y)\big),
 \quad |\alpha|=6,\quad 0\le\alpha_j\le4 .
\]
The first integer comes from \(6!/5\). Each row has Hermitian
norm \(-1\) and distinct rows are perpendicular. Normalize rows
by their six possible norm-one scalars and take unordered
orthogonal triples. This loses only permutations and the product
of the three scalars in the second term, so test all six products.
The enumeration obtains 525 row representatives and 1750 triples.
Permuting the original six coordinates covers every chart.

As an independent check the supplement lifts the scaled rows to
\((\mathbb Z/25)[i]/(i^2-2)\), multiplies out the six powers and
the product term in the truncated ring, divides coefficients by 5
and compares every coefficient with the formula above.

The supplement forms the multiplication matrices
\(T_j\xrightarrow{W_P}T_{j+6}\) by exponent subtraction. In all
10500 cases the \(j=2\) matrix has rank six. For \(j=3\) the
counts are

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrr@{}}
\toprule
rank & 10 & 9 & 8 & 7 \\
\midrule
cases & 10332 & 0 & 162 & 6 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

The code independently recomputes both ranks by reducing sparse
products of monomials with \(W_P\), and multiplies every kernel
basis vector back by \(W_P\) in the truncated ring.
For each nontrivial cubic kernel the code enumerates all its
projective \(\mathbf F_{25}\)-points and compares with the cubes of
all 651 projective linear forms. There are exactly 18 hits.
They occur just for matrices with one nonzero entry in each row
and column, and the lines are precisely the three coordinate
lines there. The cube search only needs this field because the
lines in \hyperref[eq:B3]{(B3)} are intersection lines. Full quadratic rank holds
over every extension.

\subsubsection*{Final cancellation in degree four}

By \hyperref[eq:B3]{(B3)} we must have \(\deg H_P\ge3\) for every plane. Indeed a
lower-degree annihilator could be multiplied to degree two. Thus
\(\delta=4\), every multiplicity is one and each pair of planes
meets in a line. They all contain the \textbf{same} line. To see this,
take the line \(L\) of the first two. Their vector span is the
four-space \((L^{(5)})^\perp\) in vector notation. A third plane
not containing \(L\) would be spanned by its two distinct intersection
lines and lie in this four-space. Every totally isotropic three-space
inside it contains \(L\), since it equals the right annihilator
of its own fifth powers and \(L\) pairs to zero with it in both
orders over \(\mathbf F_{25}\). This gives a contradiction.

Consequently \(H_P\) is the cube of the equation of \(L\). By
the certificate, after a permutation one plane has paired
coordinates
\[
                 (x,\alpha x,y,\beta y,u,\gamma u),
      \qquad \alpha^6=\beta^6=\gamma^6=-1,\qquad L:\ u=0 .
\]
The orthogonal space of the line fixes the first two pairs, so
the four planes use the same \(\alpha,\beta\) and four distinct
\(\gamma\)'s among the six roots. Rechoose the projection
\((x,y,u)\), valid on all four, and use exact sixth-root lifts.
These are normalized lifts, with restricted polynomial
\(-s\alpha\beta\gamma x^2 y^2 u^2\). Denote the three divided
corrections for this branch by \(v_1,v_2,v_3\). They satisfy
\[
 \alpha^5 x^5 v_1+\beta^5 y^5 v_2+\gamma^5 u^5 v_3
                   =2\alpha\beta\gamma x^2y^2u^2 .
\]
Here \(6=1\) in the residue field. Multiplying by \(u^3\)
makes each coefficient \(u^3v_i\) polynomial of degree four by
\hyperref[eq:B2]{(B2)}. The same no-syzygy argument gives the unique solution
\[
          v_1=v_2=0,\qquad
          v_3=-2\alpha\beta\gamma^2 x^2 y^2/u^3 .
\]
But the sum of the last coordinates of the four original branches
is a linear polynomial by the coefficient of degree one of the
projection polynomial. Subtract the four lifted linear terms,
divide by 5 and reduce. The sum of these \(v_3\)'s must be
polynomial. This would require \(\sum_{\rm four}\gamma^2=0\).
The six squares sum to zero, and the two omitted squares cannot
be negatives of each other because their ratio is a cube root of
unity in characteristic five. The supplement also tests all 15
choices. This contradiction proves the degree bound.

The same proof works for any rational coefficient \(s\) with
\(s-10\in25\mathbb Z_5\). Both the special sextic and the
divided coefficient \(-s/5\bmod 5\) are unchanged. The result
is a lower bound and does not establish that degree five occurs.

\textbf{Corollary.} In a presentation \(F_s=\sum_{i=1}^3 f_i g_i\) by homogeneous forms of positive degrees, the product of the three shorter degrees is at least five. All six forms constitute a regular sequence, since a common projective zero would be singular on the hypersurface. The three shorter forms cut out a complete intersection, and each component of its top cycle satisfies \hyperref[thm:II.1]{Theorem II.1}.

\subsection*{Proposition II.2. Character support and arithmetic of the pair tests}\label{thm:II.2}

From now on \(s=10\), \(\psi=5/3\) and \(X=X_{10}\). For a rational algebraic cycle class with primitive part \(v\) use
\[
 L(B)=(2\pi i)^{-2}\int_v\operatorname{Res}(B\Omega/F_{10}^3),\quad
 T_a=L(x^a),\quad |a|=12,\quad \lambda=L(M^2).
\]
In the next three results write \(F=F_{10}\), \(h=c_1(\mathcal O(1))\), and \(S_j\) for homogeneous forms of degree \(j\). Only the seven types in \hyperref[eq:C1]{(C1)} below can occur. Write \(N=1296\|v_{\rm inv}\|^2\). For the primitive projection of an integral cycle with \(\lambda\ne0\), \(N=114k^2\) with \(k\) a positive integer and \(\lambda\in\mathbf Q\). For each pair \(e\) let \(H_e=T_{111144}\) with fours on \(e\), and \(K_e=T_{003333}\) with zeros there. A nonzero projected class of this type has both tests nonzero. The ratio \(r=K_e/H_e\) is rational, independent of the active pair and congruent to \(1/9\) modulo \(13^7\). If \(\lambda\ne0\), also \(H_e\in\mathbf Q\).

\textbf{Proof.}

Use the algebraic de Rham convention, equivalently divide the period by its fixed Tate factor. This choice is important for Galois actions. Write \(I_d\) for the kernel of the matrix \(L(PQ)\) on the degree \(d\) side, with \(\deg Q=12-d\). These spaces form the apolar ideal, including the Jacobian ideal.

\par\noindent 1. The pencil is smooth for \(s^6\ne6^6\), by the six partials. In the Jacobian quotient substitute \(x_i^5=\psi\prod_{j\ne i}x_j\). The group of diagonal sixth roots of product one modulo scalars acts on numerators by their exponent vectors modulo 6 and modulo simultaneous translation. The volume form is invariant under this group. A type is the lexicographically least sorted string after these translations. Strings denoting individual exponent patterns will also be used, with coordinate order specified when relevant.
\par\noindent 2. By Griffiths residues, the primitive Hodge pieces of a fixed character are counted at the Fermat member by exponents in \([0,4]^6\) of degrees \(0,6,12,18,24\), in that order. Multiplicities are constant by smooth deformation and the group projectors. In degree 12 for the types used below the low monomials (all entries at most 4) still give a basis. Indeed every monomial of these types reduces to one by the substitution in 1, as one checks by listing the sorted exponents and repeatedly reducing a largest exponent. The count is the dimension. For the invariant character use \(x_i^6=\psi M\). In particular the low coordinate of a nonzero functional in a one-dimensional middle piece is nonzero.
\par\noindent 3. In a decomposition into three complementary products the six forms are regular, since a projective common zero would be singular. For the CI class the apolar ideal is exactly the ideal of the six forms. To recall the proof, varying the six forms realizes every degree six element of their ideal as a tangent to a family of cycles. Differentiating the periods of \(Q\Omega/F^2\) for sextics \(Q\) kills all their degree 12 multiples. These span the degree 12 part of the ideal. The quotient has perfect pairings to its one-dimensional socle of degree 12, and the CI class is primitive-nonzero in the case needed for \hyperref[thm:II.3]{Theorem II.3}. Indeed the normal Chern polynomial is \(\prod(1+d_i h)/(1+6h)\) for the three CI degrees, since the normal map is surjective everywhere. For (1,3,3) the primitive square is \(9(15-42+36)-81/6=135/2\). The intersection formula holds for a regular embedding, including generic lengths. For \hyperref[thm:II.4]{Theorem II.4} we need the ideal equality only if the pairing is nonzero.
\par\noindent 4. It suffices to work with algebraic coefficients. The equations for a decomposition and any ranks or nonvanishings used as hypotheses are constructible over algebraic numbers. Equivalently one may spread a cycle on a connected parameter space and specialize to an algebraic point, preserving its cohomology class. Galois on the finite-dimensional space spanned by algebraic classes factors through a finite group, by choosing a finite basis of cycles over number fields. Comparison between Betti, de Rham and étale cycle classes respects the group action and the intersection form. In particular the Frobenius eigenvalues on the algebraic part after twist by 2 are roots of unity. We use smooth proper base change, the finite-field trace formula, Poincaré duality and the Weil bounds in their usual smooth projective forms.

\subsubsection*{Character sieve}

The only possible types in the functional are
\[
 000000,\quad 000033,\quad 001122,\quad
 \mathcal P=\{001245,001335,001344,002244\}.                 \tag{C1}\label{eq:C1}
\]
The last four have only middle cohomology. The following table gives the multiplicities per labeled character. The three central columns are in Hodge bidegrees \((3,1),(2,2),(1,3)\). In the invariant row there is also one of each extreme type.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrr@{}}
\toprule
type & 31 & 22 & 13 \\
\midrule
000000 & 1 & 1 & 1 \\
000015, 000024, 000114, 000255, 001122 & 1 & 1 & 1 \\
000033, 000222 & 1 & 2 & 1 \\
000123 & 1 & 1 & 0 \\
000345 & 0 & 1 & 1 \\
001245 & 0 & 1 & 0 \\
001335, 001344 & 0 & 2 & 0 \\
002244 & 0 & 3 & 0 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

Here are details of the arithmetic proof of \hyperref[eq:C1]{(C1)}. For a nontrivial character \(a\) take \(q=p^n\equiv1\pmod6\) of good characteristic. Let \(m=q-1\), choose a generator \(g\), a multiplicative character \(\theta(g)\) of order \(m\), and the additive character \(e\) from the absolute trace. Put
\[
 G_k=\sum_{j=0}^{m-1}\theta(g)^{kj}e(g^j),\qquad b_i=ma_i/6.
\]
Up to simultaneous inversion of the character the \textbf{untwisted} Frobenius trace is
\[
 \frac{1}{mq}\sum_{k\bmod m}
   \left(\prod_i G_{k+b_i}\right)G_{-6k}\theta(-10)^{6k}
 +\frac1q\sum_{v\in\{a_i\}}(-1)^{\#\{i:a_i=v\}-1}
   \prod_{a_i\ne v}G_{b_i-mv/6}.                              \tag{C2}\label{eq:C2}
\]
For the torus use \(y_i=x_i^6/M\). The quotient conditions are product 1 and sum 10, and each fiber is a diagonal group torsor. Frobenius translation on the roots gives weight \(\prod_i\theta(y_i)^{b_i}\), by taking sixth roots with product one. Orthogonality for product and sum gives the first term. Additive frequency zero contributes zero since the character is nonconstant. On a coordinate stratum the surviving coordinates give a projective Fermat equation. The character must be constant, say \(v\), on the missing indices to be trivial on the stabilizer. Subtract \(v\) from all entries. On the remaining indices use the projective sixth-power map and sum the shifted weights over nonzero values with sum zero, dividing by \(m\). Additive orthogonality gives the product of Gauss sums divided by \(q\). Each retained index of value \(v\) contributes \(G_0=-1\). Summing over all nonempty subsets of missing indices gives the sign in \hyperref[eq:C2]{(C2)}. All ambient cohomology cancels for a nontrivial character.

The computation realizes roots of unity in a prime field of order \(r\equiv1\pmod{pm}\) with \(r>20q^2\). Both choices of sixth root are tested. Traces are in \(\mathbb Z[z]\), \(z^2-z+1=0\), by the projector or point sums and integrality of eigenvalues. Their two integer coefficients have absolute value at most \(10q^2\) by the Weil bound and the displayed dimensions. Thus the two reductions determine them uniquely. The extension fields use \(u^n=d\) with \(d\) a nonpower for \(n=2\), and the norm of the chosen generator at \(13^2\) is the generator 2 at 13. At 31 the generator has value 3, and the norm from the quadratic extension is 13, equal to the eleventh power of 3. Thus the supplement inverts the character for the second trace there, since 11 is minus one modulo six. This makes the traces compatible. As an independent check, the supplement counts the weighted points for all prime-field entries again over the integers. It joins two ordered triples by sum and product on the torus and counts every proper nonempty coordinate support separately, fixing one nonzero projective coordinate to one. The following are the inputs to the exclusions.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrrr@{}}
\toprule
type & 13 & 169 & 31 & 961 & 67 \\
\midrule
000024 & -299 &  & 155 &  &  \\
000015 & 13 &  & -2139 &  &  \\
000033 & 65 & 4225 & 1054 & 1110916 &  \\
000114 &  &  & \(-310+744z\) & \(-1291584+1522224z\) &  \\
000123 & \(130+52z\) & \(-16562-18928z\) &  &  &  \\
000222 &  &  & -837 & -967727 &  \\
001122 &  &  &  &  & 8375 \\
001245 &  &  &  &  & -4489 \\
001344 &  &  &  &  & 4489 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

Divide traces by \(q^2\) henceforth. The elementary symmetric functions of the normalized eigenvalues satisfy \(e_{n-j}=e_n\overline{e_j}\) in dimension \(n\), since they have absolute value one. Newton's identity gives \(e_2\) from two traces. For 000114 at 31 we get \(e_2=(434-744z)/961=\overline{e_1}\), hence determinant \(+1\). For 000123 the determinant is \((91+104z)/169\). For 000222 at 31 the second coefficient is \(28/31\), forcing determinant \(+1\). The resulting polynomials, with denominators cleared, are
\[
 \begin{gathered}961X^3+(310-744z)X^2+(434-744z)X-961,
\\ 169X^2-(130+52z)X+91+104z,
\quad 31X^4+27X^3+28X^2+27X+31 .\end{gathered}
\]
None has a root of unity. The supplement takes norms when necessary and computes coprime reductions against \(X^n-1\) for every \(\varphi(n)\le6\), using \(n\le2\varphi(n)^2\) from the prime factors. Inverting the characters excludes 000255 and 000345 as well.

For 000024, 000015 and 000033 the character is either its own inverse or carried to its inverse by a coordinate involution \(\tau\). Pairing with \(\tau\) on the second argument gives a symmetric nondegenerate form over \(\mathbb Q_\ell\) for split \(\ell\equiv1\pmod6\). It is nondegenerate on the algebraic part by Hodge positivity on primitive real classes, pairing opposite characters perfectly, and comparison. Frobenius at the indicated primes acts orthogonally after twist.

In the rank three cases a nonzero algebraic part would be one-dimensional by the middle multiplicity. On its fixed two-dimensional orthogonal complement both Frobenius operators have determinant one since the traces are nonintegral and a determinant minus one isometry in dimension two has trace zero. In the rank four case assume algebraic dimension two. At both primes \(e_2=0\). Determinant plus one would give the reciprocal polynomial \(X^4-tX^3-tX+1\) for trace \(t\), again certified to have no root of unity. Determinant minus one gives roots \(1,-1\) and a pair of product one with nonintegral trace \(t\). That pair is necessarily on the two-dimensional complement.

For an oriented isometry in dimension two with trace \(b\ne\pm2\), the square class of \(b^2-4\) is minus the determinant of the form. Indeed subtract half the trace to obtain a skew adjoint matrix, then diagonalize the form. Here are the possibilities after clearing square denominators, with a separating split prime for each pair.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrr@{}}
\toprule
type & 13 & 31 & separating primes \\
\midrule
000024 & -576 & -2548, -3168 & 19, 19 \\
000015 & -480, -532 & -2400 & 7, 67 \\
000033 & -651 & -2688 & 43 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

In each comparison the product is a nonsquare unit there. This proves the two exclusions and bounds the algebraic dimension of 000033 by one. The rank three entries use both signs for the algebraic line whenever allowed by the trace bound. Different comparisons may use different auxiliary primes since the algebraic representation is defined on cycles, with the same Frobenius trace there under comparison.

\subsubsection*{Norms attached to characters}

Write \(v_\chi\) for the Betti projection and put
\[
 n_\chi=1296\langle v_\chi,v_{\bar\chi}\rangle,\qquad N=n_1,\qquad n_e=n_{000033(e)}.
\]
All these numbers are nonnegative by primitive Hodge positivity and their sum is \(1296v^2\). For \(N,n_e\) they are integers by Fourier summation. Indeed the primitive classes here come from integral classes of integral degree. Each \(\langle v,g v\rangle\) is integral up to subtraction of the same \(\deg^2/6\), and the constant contributes an integer in the trivial sum. We also use \(\langle v,g\pi v\rangle\) for coordinate permutations \(\pi\).

For disjoint edges \(e,f\), put \(Z_{ef}=T_a\) with 1's on \(e\), 3's on \(f\), 2's elsewhere. Other matrix positions are zero. The 90 entries have distinct labels and reversal switches to the inverse. For \(\lambda\ne0\) their total contribution is
\[
 \sum_{\chi\text{ of type }001122} n_\chi
       =N\sum_{e,f}|Z_{ef}/\lambda|^2.                         \tag{D1}\label{eq:D1}
\]
To see this, use the Griffiths middle cup product, a common scalar times the degree 24 Jacobian pairing. Both opposite products, invariant and \(Z\), are \(M^4\). The two \(Z\) tests of opposite labels have the same Hermitian norm in the middle Hodge space, since a permutation interchanges them up to sign. Their complex lines are conjugate in Betti cohomology. Their bilinear pairing therefore has absolute value equal to their common squared norm, just as for the invariant test on its real line. This proves \hyperref[eq:D1]{(D1)}, including the normalization. In using pole three tests only their middle graded images enter.

In the comparison with the invariant line suppose temporarily that \(\lambda\ne0\). Suppose some \(H_e\ne0\). Write \(r=K_e/H_e\). This number is rational and independent of the active edge. Indeed the rational Betti algebraic projection is a line carrying a sign under Galois. Both de Rham coordinates transform by the same sign, and permutations identify the lines with the same orientation factor on the tests. In units of the invariant middle product the Gram matrix of the two tests is
\[
 \begin{pmatrix}\psi^2&1\\1&\psi^4\end{pmatrix}.
\]
The two squares reduce to \(\psi^2 M^4,\psi^4 M^4\) by the Jacobian relations. Inverting gives
\[
 n_e=N\,g(r)(H_e/\lambda)^2,\qquad
 g(r)=\frac{\psi^4-2r+\psi^2 r^2}{\psi^6-1}.                  \tag{D2}\label{eq:D2}
\]
Here the squares in the formula are algebraic squares. In particular \(g(r)>0\) for real \(r\), by positive definiteness. An analogous bilinear formula holds for two projected cycles. Under this hypothesis we prove below that \(\lambda\) and \(H_e\) are rational in the algebraic normalization.

\subsubsection*{The invariant lattice and the finite traces}

We first show
\[
             N=114k^2,\qquad k\in\mathbb Z_{>0}
             \quad\text{if }\lambda\ne0.                       \tag{D3}\label{eq:D3}
\]
We record how the finite inputs can be obtained. For \(q=p^n\equiv1\bmod6\), \(m=q-1\), let \(\theta\) be a generating multiplicative character, and let \(G_j\) be its \(j\)-th power Gauss sum for the absolute trace additive character. In particular \(G_0=-1\). For \(w=0,2\), the untwisted primitive trace for the invariant and pair systems respectively is
\[
 \frac{\sum_{j\bmod m}G_j^{6-w}G_{j+m/2}^{w}G_{-6j}
             \theta(-10)^{6j}}{mq}+\frac{b_w}{q},
 \qquad b_0=-1,\quad b_2=-G_{m/2}^2-G_{m/2}^4.                \tag{D4}\label{eq:D4}
\]
On the torus the quotient coordinates \(y_i=x_i^6/M\) have product one and sum 10. The torsor translation weights are 1 or the quadratic character on the product of the distinguished two \(y_i\). Multiplicative and additive orthogonality for the product and sum give the displayed numerator at nonzero additive frequencies. For \(w=2\) a nonempty set of missing coordinates has to lie in one constant block of the label. Subtract that constant, and use the sum-zero equation on the remaining projective sixth powers. Every retained zero exponent supplies \(G_0=-1\). Summing over nonempty missing subsets of each block gives the two negative products in \(b_2\). For \(w=0\) the zero frequencies, including the torus and every nonempty proper support, contribute
\((q^6-1)/(mq)\). The proper supports at nonzero frequencies contribute
\(\sum_{j=1}^5\binom6j(-1)^j/q=-2/q\). Subtract the ambient \(1+q+\cdots+q^4\). This leaves the correction \(-1/q\).

The supplement uses a prime modulus greater than \(10q^2\) with roots of order \(pm\). The traces are rational integers by the rational projectors and integrality, and have absolute value at most \(5q^2\), so the lifts are unique. For \(n=2\) it uses \(u^2=D\) for a nonsquare \(D\). The only nontrivial character used is quadratic.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrr@{}}
\toprule
\(q\) & invariant & pair \\
\midrule
13 & -6 & 65 \\
31 & 637 & 1054 \\
961 & 1727237 & 1110916 \\
61 & 2569 & 3904 \\
3721 & 39636629 & 12517444 \\
73 & 9874 & 8833 \\
5329 & 51386594 & 3330625 \\
139 & 25563 & 41700 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

The invariant Betti form of rank five has determinant of square class 6. Transport to Fermat and act by a sixth root on one coordinate. The eigenvalues have exponents \(1,2,3,4,5\). Each of the order three and order six rational planes has determinant class 3 by the invariant symmetric form of a rotation (use a vector and its rotate). The order two line has square class 6. Indeed project the plane \(x_{2i}=\sqrt{-1}\,x_{2i+1}\) onto the full diagonal character of exponents all 3. The three independent changes of the ratios by powers of a primitive sixth root have weights \((-1)^{j_1+j_2+j_3}\). The intersections for zero, one, two and three unchanged ratios are \(0,1,-4,21\). For one the intersection is transverse at a point. For two the excess line bundle has degree \(-3-1=-4\) from \(c_1(N_{\mathbf P^2/X})=-3h\) and the line normal in the other plane. For three use \(c_2((1+h)^3/(1+6h))=21h^2\). The weighted average is \(1/6\).

At 31 put \(s=31^2\), and divide Frobenius by \(s\). It is an orthogonal operator in dimension five. Remove a real root \(\epsilon\) equal to its determinant, leaving two reciprocal pairs. For \(a=637-\epsilon s\), \(b=(a^2-1727237+s^2)/2\), the remaining polynomial has coefficients \(1,-a/s,b/s^2,-a/s,1\). Its values at \(1,-1\) multiplied by \(s^2\) are
\[
 (874944,2120400)\quad(\epsilon=1),\qquad
 (5793342,-349370)\quad(\epsilon=-1).
\]
The negative value is impossible for unit reciprocal pairs. The algebraic line, if present, must therefore carry \(+1\), and the quartic is the polynomial on its orthogonal complement. The determinant of that complement has square class 19, since \(874944\cdot2120400=19\cdot312480^2\). Indeed for the normalized isometry \(T\), the form times \(T-T^{-1}\) is invertible alternating, and in dimension four \(\det(T-T^{-1})\) is the product of the two polynomial values. This works in every \(\mathbb Q_\ell\) with \(\ell\ne31\) by comparison. It gives the rational square class since a nonsquare rational is nonsquare at infinitely many primes. The invariant algebraic line thus has norm class \(6/19\), equivalently 114. This proves \hyperref[eq:D3]{(D3)} by integrality and squarefreeness.

We also need the rationality of \(\lambda\). The invariant test has de Rham middle square \(B(\psi)=B(0)/(1-\psi^6)\). For clarity, in the residue pairing the trace on the Jacobian socle is normalized by the Hessian, whose trace is constant in a smooth family (equivalently use the Grothendieck residue of the Jacobian determinant). Divide the Hessian by 6 entrywise. The diagonal entries are \(5x_i^4\), and the other entries are \(-\psi M/(x_ix_j)\). In a determinant term moving \(j>0\) indices the monomial is \(M^{j-2}\prod_{\rm fixed}x_i^6\), hence contributes the extra factor \(\psi^{6-j}\) to \(M^4\). The sum of signed numerical coefficients at \(\psi=1\) is zero, the determinant of the matrix with diagonal 5 and other entries \(-1\). This proves the ratio. At Fermat the projected plane above is defined over \(\mathbb Q(\sqrt{-1})\) and complex conjugation negates its projection, by changing all three ratios by \(-1\). Its middle test is nonzero with square of class \(-1\). Hence \(B(0)\) has square class \(-6\). Since \(1-\psi^6=-19(28/27)^2\), \(B(\psi)\) has square class 114. Now \(\lambda^2=(N/1296) B(\psi)\) is a rational square, as claimed.

\subsubsection*{The two pair coordinates at 13}

We prove for an active pair that
\[
                  r\equiv 1/9\pmod {13^7},\qquad H_e\in\mathbb Q\ \text{if }\lambda\ne0.       \tag{D5}\label{eq:D5}
\]
The filtration calculation of the ratio does not require the temporary hypothesis on the invariant line. The congruence alone will be used to identify a bounded integer. We do not assume a rational reconstruction of \(r\).

Here are the comparison and precision details of the calculation. Work at the good split prime \(p=13\). On the complement in projective space put
\[
 [b]=(k-1)!\,x^b F^{-k}\,\Omega/M,\qquad b_i>0,\quad
 \sum b_i=6k .
\]
Use the residue identification of \(H^5\) of the complement with primitive \(H^4\) with a negative Tate twist. On forms we compute pullback by the projective \(p\)-power lift on the tube of the complement, divided by \(p\) to undo this twist. This is the rigid cohomology Frobenius, compared by residue with crystalline Frobenius on the smooth proper hypersurface. The lift is defined on a strict neighborhood because \(F(x^p)\equiv F(x)^p\bmod p\).

In order, the integral residue basis for the pair is
\[
                 111144,\quad 222255,\quad 444411,\quad 555522          \tag{D6}\label{eq:D6}
\]
in \textbf{positive} \(b\) notation. The filtration indices are \(3,2,2,1\). Here and in the pole bound one can use the log de Rham lattice of the smooth pair over \(\mathbb Z_{13}\). We spell out why these coordinates suffice integrally.

\par\noindent\(\bullet\)\enspace The residue sequence on the nontrivial character identifies log cohomology with the corresponding hypersurface cohomology shifted by one. The ambient character is trivial. The graded Hodge modules on this summand are given by the degree \(6j\) Jacobian quotient in index \(4-j\). Indeed contraction with the volume form identifies \(\Omega_X^{4-j}\) with \(\wedge^j T_X\). The exterior resolution from \(T_X\to T_{\mathbf P}|_X\to O_X(6)\) ends in \(O_X(6j)\). The positive twists have no higher cohomology by the Euler sequence and restriction. The untwisted ambient exterior power is \(\Omega_{\mathbf P}^{5-j}(6)|_X\), whose higher groups can contribute only the trivial character by restriction and the projective space calculation. The last cokernel on sections gives the asserted Jacobian quotient. The Jacobian quintics are regular in both fibers. The character dimensions agree by the graded Koszul resolution, and the low monomials in \hyperref[eq:D6]{(D6)}, after subtracting one, span in both fibers. For the latter assertion, use the quintic substitutions. Repeatedly reducing a largest entry either reaches the low box or cycles with factor \(\psi^6\ne1\). In this label the residue multiplicities modulo six distinguish the two blocks, so an unordered cycle still has length six. The low count equals the dimension.
\par\noindent\(\bullet\)\enspace The same sequences with the Koszul exactness give base change on the nonambient summand. Hodge to de Rham degeneration for the liftable fiber in dimension less than 13 and equality of dimensions give free filtered modules here. The symbol of each low residue test is the corresponding product of Kodaira-Spencer actions on the volume form. This follows from the connecting maps in the exterior resolution, or by differentiating in \(j\) sextic directions. Each numerator splits into \(j\) sextics and the differentiation factor \(j!\) is a unit. The small pole forms lift integrally, also by the pole bound below. Thus their graded basis gives the claimed lattice basis.

For an integral projective top form of pole order \(m\), the loss of precision in this lattice is at most \(5\lfloor\log_p(m-1)\rfloor\) for \(m\ge2\), zero for \(m=1\). Here is a useful coarse proof. Include the log complex into the complex of log forms twisted in every degree by \((m-1)X\), with the meromorphic differential. Locally in a smooth coordinate \(t\) defining \(X\), the quotient consists of the negative powers \(t^{-a}\), \(1\le a\le m-1\), with log differentials. This calculation can be made in the completion along \(X\), choosing lifts of coordinates on \(X\) by smoothness, since the quotient uses only finite principal parts. Contraction by \(t\partial_t\) gives a homotopy for multiplication by \(-a\) on that power. The cohomology sheaves are killed by the least common multiple of the \(a\)'s and the degree zero kernel is zero by torsion freeness. The sheaf to hypercohomology filtration in degree five has at most five remaining pieces. Multiplying by the fifth power of that least common multiple therefore puts the class in the image of log cohomology. This proves the bound after restriction to the complement.

Write \(\Delta=F^p-F(x^p)\). The \(j\)-th binomial correction in the pullback, divided by \(p\), has numerator divisible by \(p^{4+j}\), pole order \(p(k+j)\). For \(k\le4,\ j\ge15\) the bound
\[
        4+j-5\lfloor\log_{13}(13(k+j)-1)\rfloor\ \ge\ 9
\]
holds, including at the jumps. Thus keep \(J=14\). Expanding \(\Delta^j\) and collecting \(F(x^p)^i\) gives the coefficient
\[
 (-1)^i\binom{k+i-1}{i}\binom{k+J}{k+i}
                  \frac{p^4(k-1)!}{(p(k+i)-1)!}.
\]
For \(r_0\) copies of the product term and \(t_l\) copies of the respective pure powers with \(r_0+\sum t_l=i\), multiply by the multinomial coefficient times \((-10)^{r_0}\) and use the vector \(p(b+6t+r_0\mathbf1)\). All computations keep the largest factorial valuation as extra precision through the sum.

Reduction is the exact logarithmic derivative relation
\[
          [c+6e_i]=\psi[c+\mathbf1]+(c_i/6)[c].                       \tag{D7}\label{eq:D7}
\]
When \(c_i=0\) the last summand is omitted. The relation follows by differentiating \(x^c/F^{|c|/6}\) in a logarithmic direction, with the other log factors, or by Griffiths reduction. Reduce a largest component. When the spread exceeds six, subtracting six from the largest strictly decreases the sum of squared deviations from the mean and the uniform shift does not affect it. At spread at most six the same-degree branch stops or returns after six steps, so the divisor is \(1-\psi^6\), a unit. Sorting is just memoization of scalar coefficients. Throughout, the residues mod six in the four positions of the first block agree, and differ by three from those of the second block. The multiplicities recover their identities, so no permutation sign is inserted into \hyperref[eq:D7]{(D7)}.

With images in rows, the result modulo \(13^9\) is
\[
 \begin{pmatrix}
7544047615&7080190611&8287848556&7431532654\\
5500646814&2697144346&4078224683&2932689110\\
652142439&6697432820&6586398468&4161848418\\
2474336423&2286690276&5349001892&4381408382
 \end{pmatrix}.
\]
Its trace is 65 modulo \(13^9\), as in \hyperref[eq:D4]{(D4)}.

In fact the elementary symmetric coefficients are
\[
        65,\quad 0,\quad -65p^4,\quad -p^8.
\]
They are rational integers by the trace formula on this rational summand, compatibility at good reduction and integrality of the eigenvalues. The Weil bounds \(\binom4j p^{2j}<p^9/2\) certify the lifts from the matrix. The normalized characteristic polynomial is
\[
              (T^2-1)(T^2-(5/13)T+1).
\]
The last factor has no root of unity, since a root and its inverse would have a nonintegral rational sum. The algebraic representation after twist is finite and unramified here by smooth proper base change with an auxiliary prime different from 13. Thus only the two simple signs can occur on its crystalline realization. More explicitly, the local finite representation is unramified also with 13-adic coefficients by comparison on cycles. Its crystalline realization before twist sits in filtration two with eigenvalues equal to the signs times \(p^2\), by good reduction comparison and cycle compatibility. For a negative sign the first three rows of the matrix plus \(p^2 I\) must be dependent. After dividing those rows by \(p^2\), the first three columns modulo 13 are
\[
                 (1,0,0),\quad(2,11,10),\quad(2,8,8)
\]
written as rows. The determinant is 8 modulo 13. This excludes that sign and proves that the algebraic dimension is at most one.

For the positive sign, pair the basis with the algebraic line, obtaining a nonzero column \((0,2H_e,2K_e,L_4)^t\), up to a common scalar. The initial zero is the filtration-three pairing. Frobenius compatibility of the cup product makes this a right eigenvector of the row matrix for \(p^2\). Subtract \(p^2 I\), take rows two and four divided by \(p^2,p\) respectively, and discard column one. Write them as \((a,b,c),(d,e,f)\). The minor \(bf-ce\) is 2 modulo 13, so \(H_e\ne0\), and
\[
              r=(cd-af)/(bf-ce)=13944115\bmod 62748517,
\]
the inverse of 9 modulo \(13^7\).

Finally the common sign character for the pair lines is unramified outside \(2,3,7,19\) by good reduction, since \(10^6-6^6=2^{10}7^2\,19\). It is plus at 61 and 73. In fact the normalized second symmetric coefficient at each is nonzero by \hyperref[eq:D4]{(D4)}, forcing determinant plus by orthogonality. The reciprocal quartic has nonzero value at \(-1\), checked by Newton's identity. At 139 the normalized trace \(300/139>2\) rules out a negative eigenline. Of squarefree signed products of \(2,3,7,19\) only \(1,-3\) are squares locally at all four primes \(13,61,73,139\). Equation \hyperref[eq:D2]{(D2)}, with \(\lambda\) rational and \(g(r)>0\), forces a nonzero \(H_e\) to be real, excluding \(-3\). This completes \hyperref[eq:D5]{(D5)}.

\subsection*{Theorem II.3. A hyperplane and four cubics}\label{thm:II.3}

There is no complex three-product presentation of \(F=F_{10}\) of shorter degrees \((1,3,3)\). This includes singular and nonreduced complete intersections.

\textbf{Proof.}

Suppose \(F=L_1 g+f_2g_2+f_3g_3\) with one linear form and four cubic forms. The four cubics on \(L_1=0\) are regular by the six-form regularity. They cut a scheme of length 81, and every derivative of the restricted sextic belongs to their ideal. This is a scheme inclusion, with no assumption of ordinary nodes. In particular the section cannot be smooth. Write \(L_1=\sum l_i x_i\). We have
\[
 \sum_i l_i T_{b+e_i}=0\quad (|b|=11),\qquad
 \operatorname{rank}(L(PQ))_{\deg P=1,2,3,4}=5,15,31,50              \tag{C3}\label{eq:C3}
\]
by the CI Hilbert series. Testing \(b\) from \(M^2/x_i\) gives \(l_i\lambda=0\), since every other term has excluded type 000015. Thus \(\lambda=0\) and there is no invariant part.

We use the following exact linear elimination repeatedly. For a prescribed support of size \(n\) put it first, and multiply coordinates \(T_a\) by \(\prod_{i<n} l_i^{a_i}\). Then the lowering equations on these new coefficients have all weights 1 on that support. For a list of possible exponents make a row for each lowered exponent, placing a 1 in the column of every source that lowers to it. A column identically zero on the rational kernel is forbidden. When the original support is closed under \(a\mapsto4-a\) we can also discard its opposite, iterating to stability. This last property holds for rational classes at the Fermat member by the full diagonal group and complex conjugation. It holds for the low pattern 112233 at 10 as well. Indeed this is the unique middle coordinate of its character, and the opposite character detects the conjugate projection of a rational Betti class. Perfect pairing and the Hodge decomposition give the assertion. No claim of equality of individual normalized periods under conjugation is needed.

We first dispose of the special type 001122. Denote its 112233 array by \(Z\) and the 012234 array of type 001245 by \(A\). Here these letters denote arrays, independently of the notation for a surface. At a Frobenius \(\sigma\) above 67 fixing sixth roots, the algebraic \(Z\) coordinates are fixed, and \(A\) is negated. Indeed 001122 has a one-dimensional middle space and an orthogonal pairing using an involution as above. If present, an algebraic line has sign plus since \(125/67+1>2\). The 001245 trace is \(-1\) after twist. Moreover on type 001344 the trace is 1 in dimension two, so its two unit complex eigenvalues are primitive sixth roots. No vector there is fixed by \(\sigma^2\). These statements apply to the algebraic de Rham coordinates because the tests are defined over the ground field and the cycle action compares with the finite Galois representation. The inverse Frobenius convention gives the same statements.

Assume \(Z\ne0\). Rows of patterns 111233 and 112223 in \hyperref[eq:C3]{(C3)} involve only \(Z\). They are exactly the linear annihilator equations of the array on permutations of 001122 obtained by subtracting the all-ones vector from the indices of \(Z\). Write \(W\) for this linear annihilator. The pruning just described gives the following counts.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrrrr@{}}
\toprule
support size & 1 & 2 & 3 & 4 & 5 & 6 \\
\midrule
initial kernel dimension & 30 & 18 & 12 & 8 & 5 & 5 \\
surviving indices & 0 & 0 & 36 & 0 & 0 & 90 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

For size three the two triples each have pattern 123 before subtraction. The rows on the supported triple require antisymmetry in 1 and 2, and in 2 and 3 after scaling. We have \(l,\sigma l\in W\). They are independent. Otherwise the 012233 rows, which have one \(Z\) and two \(A\) terms, separate under \(\sigma\), forcing \(l_i Z_a=0\) at each index with \(a_i=1\). For support three this contradicts the stated 123 pattern and for full support it is immediate.

It follows that \(W\) is generated by two vectors on disjoint triples. Here is the support argument. Two independent vectors have union of support six, since a general combination has size three or six and in size three one could cancel a coordinate. In their pencil each nonempty cancellation set has size three, so they partition the six indices into two triples. A third independent vector would give two independent vectors vanishing at the same fixed index, impossible by the union argument. The two supported lines are fixed by \(\sigma\) because \(Z\) is fixed. Therefore \(l\) is full, and \(\sigma l\) rescales its two triples by distinct nonzero factors \(r,s\). Also \(\sigma^2 l\) is proportional to \(l\). Indeed two independent solutions for the same \(A,Z\) subsystem on the rows 012233, 012224 and the two defining patterns of \(W\) would make both supported lines solutions. Applying \(\sigma\) to either line gives the previous separation contradiction.

The 111134 rows imply \(l_i H_{ij}=l_j H_{ij}=0\), so both \(H,K\) vanish here. Average the class over the finite action of \(\sigma^2\). This preserves \hyperref[eq:C3]{(C3)}'s linear equation, \(A,Z\), and the zero components, and removes type 001344. No rank statement for the averaged class is needed.

\subsubsection*{Elimination on two triples}

Now normalize every entry by \(l^a\), including \(A,Z\). The Jacobian substitution at position \(i\) contributes a factor
\[
 w_i=\psi l_i^6/\prod_j l_j.
\]
The normalized \(Z\) is alternating on each triple, supported on 123|123. Write \(z_0\ne0\) for its sorted value. The 012224 equations, and the 012233 equations where the \(Z\) term is zero, split into separate sums on the two triples, by applying \(\sigma\) and using \(r\ne s\). Their kernel on the 360 entries of \(A\) has dimension 84. The code checks that the support is limited to
\[
 012|234,\quad 024|123,\quad 023|124
 \quad\text{and their block reversals}.
\]
On the first pattern the 234 block is alternating. In detail the supplement omits the 023|123 and 123|023 lowerings in the 012233 rows and takes the two block sums separately. Its rational kernel has 12 basis vectors on six entries each, alternating on 234, and 72 on two entries each in the other four patterns.

On 023|123 the normalized equation is \(z_0+c+a=0\), where \(c=A_{024|123}\), \(a=A_{023|124}\). Applying \(\sigma\) to the original equation and using the same normalization gives \(rz_0-rc-sa=0\). Hence \(a\ne0\). This two-equation solution holds with the permutation signs at every ordering, since the corresponding 3 and 4 in the affected positions are uniquely determined. Thus both arrays are alternating in each triple. Similarly \(b=A_{124|023}\ne0\), \(d=A_{123|024}\), and \(z_0+d+b=0\).

Compare the two 011234 rows formed by lowering either 4 in 014|124. They have the same 011244 term, the 011334 term has been removed, and the 011235 term reduces by one Jacobian substitution. Subtracting gives
\[
 a+w_5 b=c+w_2 A_{120|234}
\]
with positions numbered from zero. Permuting the last triple and dividing by its sign replaces \(w_5\) by any weight there, leaving the other quantities unchanged. Consequently all three weights there agree. Interchanging the triples proves the same for the first three. Call the weights \(u,v\) respectively. In particular \((uv)^3=\psi^6\).

All normalized relations now commute with the permutations inside either triple. Project onto the alternating part in both, preserving \(z_0,a,b,c,d\). Denote a sorted projected entry by its two blocks. The supplement lists the fourteen rows on distinct sorted triples of total degree eleven in the constant ALT. For transparency, put \(E=T_{014|124}\), \(G=T_{124|014}\), \(D=T_{024|024}\) after projection. The rows 012|134 and 134|012 give \(T_{012|234}=-vd\) and \(T_{234|012}=-uc\). The four rows 013|124, 014|123, 124|013, 123|014 give
\[
 E=-a-vb=-c+uvd,\qquad G=-ua-b=-d+uvc.
\]
The rows 014|024 and 024|014 give
\[
 D+uv(d+a)+E=0,\qquad D+uv(b+c)+G=0.
\]
Substitute \(c=-z_0-a, d=-z_0-b\). Subtracting the two relations from the first display of \(E,G\), then the two equations for \(D\), gives
\[
 (2+uv-u)a-(2+uv-v)b=0,\quad
 2uv(a-b)+(u-1)a+(1-v)b=0.
\]
Their sum gives \((1+3uv)(a-b)=0\). Thus \(a=b\ne0\) and \(u=v\). All \(l_i/l_j\) are sixth roots of unity. This contradicts independence of \(l,\sigma l\), proving \(Z=0\).

\subsubsection*{Removing 000033}

Suppose some \(H_{ij}\ne0\). By the 111134 rows the support of \(l\) avoids both positions, so its size is at most four. Size one would be a coordinate hyperplane, giving a smooth Fermat section. For size two the relations \(x_i^6=\psi M\) for both supported variables imply the sixth power of their proportionality constant is 1, since \(M\) is nonzero in the apolar quotient by the \(H\) test. In coordinates \(u,\alpha u,y_1,\ldots,y_4\) the section is
\[
 2u^6+\sum y_j^6-10\alpha u^2\prod y_j,\qquad \alpha^6=1.
\]
It is smooth. The logarithmic derivatives on the torus would give \(u^6=y_j^6=\psi M\) for all four, impossible by taking the product, and off the torus the remaining pure powers preclude singularity. This contradicts the degree 81 inclusion.

For sizes three and four take all degree 12 indices of the four pure types and of 000033. In the latter keep only those whose reduced low entry is 111144 with both 4's outside the support or 003333 with both zeros outside, as required by the simultaneous vanishing lemma. Allow the higher entries to be independent even of their reductions. With unit lowering coefficients the column counts are 2274 and 2258, and the rational kernel dimensions are 219 and 131. Every kernel vector vanishes on \textbf{all} 003333 coordinates in both calculations. This is the exact row test filters in the supplement. It contradicts the lemma again. Hence only \(\mathcal P\) remains.

\subsubsection*{The pure characters and passage to Fermat}

The remaining class stays Hodge on the smooth pencil under parallel transport, since the four character systems have only type \((2,2)\). We explain carefully why the \textbf{upper} rank bounds of \hyperref[eq:C3]{(C3)} transport. Work in the local space of smooth sextic equations. The analytic locus of the marked primitive class staying Hodge has tangent kernel \(I_6\). Indeed differentiating the periods against filtration three gives the pairings with products of sextics, up to a nonzero constant, and the derivative of the top period contributes zero. For a rational class the vanishing of filtration-three periods suffices. The map from six forms to the sum of their three products has derivative with image exactly \(I_6\). Its nearby cycles give the transported class by flatness of the CI family, or by its relative Koszul class. Restrict parameters to a slice giving an injective derivative of that dimension. Choose independent period equations cutting out a smooth germ of that same dimension by the implicit function theorem. The slice image is open in this germ, which contains the Hodge locus. Thus the Hodge locus near the given point is realized by such decompositions. On the pencil the rank bounds hold on an open disk and hence along any smooth path to Fermat by analytic continuation of minors. This argument does not assume that the equations of the six forms themselves have good limits.

At Fermat choose a nonzero linear annihilator, which exists by the first bound. Normalize it on its support as before. Use all 1170 low indices of \(\mathcal P\), with the opposite-index pruning of \hyperref[eq:C3]{(C3)}. Here are the exact dimensions.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrrrr@{}}
\toprule
support size & 1 & 2 & 3 & 4 & 5 & 6 \\
\midrule
first kernel & 270 & 162 & 99 & 60 & 36 & 5 \\
final indices & 0 & 120 & 0 & 156 & 120 & 1170 \\
final kernel & 0 & 24 & 0 & 4 & 1 & 5 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

The class is still nonzero by transport and primitive Hodge positivity. Appendix A excludes each of the four possibilities. This proves the theorem.

\subsection*{Theorem II.4. Two vanishing results}\label{thm:II.4}

The fundamental cycle of any complete intersection of type \((2,2,2)\) or \((2,2,3)\) on \(X_{10}\) has zero primitive invariant projection. The conclusion concerns the whole scheme with its multiplicities.

\textbf{Proof.} Its regular ideal expresses the sextic as three products. By \hyperref[thm:II.2]{Proposition II.2} an apolar quadric evaluated against \(x_i^{10}\) contributes only its square coefficient times \(\psi^2\lambda\). Indeed the other exponent types are excluded by \hyperref[eq:C1]{(C1)}. If \(\lambda\ne0\), three such quadrics would all vanish at every coordinate point, contradicting \(F(e_i)=1\). This proves the first assertion. For the second we need a stronger estimate.

\subsubsection*{Arithmetic of a singular cubic pairing}

Work with the second complete intersection, assuming \(\lambda\ne0\). Let \(R\) have diagonal \(\psi\lambda\) and off-diagonal entries \(H_{ij}\). We use \(1296v^2\le124416\), as verified below. Suppose \(R\) is singular. Then \(H\ne0\), and with zero diagonal the real symmetric matrix
\[
                      B_{ij}=\sqrt{N g(r)}\,H_{ij}/\lambda
\]
has entries of squares \(n_e\) and an eigenvalue \(-\psi\sqrt{N g(r)}\). Its entries are algebraic integers. The square of that eigenvalue,
\[
                         D=\psi^2 N g(r),
\]
is both rational and an algebraic integer. Since the other five eigenvalues sum to the opposite of this eigenvalue, Cauchy gives
\[
             2\sum_e n_e=\operatorname{tr}B^2\ \ge\ 6D/5.              \tag{D8}\label{eq:D8}
\]
Equation \hyperref[eq:D5]{(D5)} gives \(g(r)=7/19\bmod 13^7\) by substitution in \hyperref[eq:D2]{(D2)}, with unit denominators. Hence \(171D-175N=0\bmod 13^7\). Both nonnegative terms are strictly below \(13^7\) by \hyperref[eq:D8]{(D8)} and the budget. This proves exactly
\[
             D=175N/171,\qquad g(r)=7/19,\qquad
             n_e=42 h_e^2,\quad h_e=kH_e/\lambda\in\mathbb Z .          \tag{D9}\label{eq:D9}
\]
The integrality follows from rationality and squarefreeness of 42.

We use two integral Fourier restrictions.

\par\noindent\(\bullet\)\enspace For an edge in the last two positions take the order nine subgroup of labels \((0,0,0,2j,2l,-2j-2l)\) with \(j,l\bmod3\). Adding any nonzero member to \(000033\) gives an excluded type. Relabel for each edge. Summing the nine Fourier coefficients thus gives \(n_e\) alone, equal to nine times a signed sum on the annihilator subgroup. The constant hyperplane correction cancels since the order two character remains nontrivial there. Therefore \(9\mid n_e\) and \(3\mid h_e\). The zero-diagonal matrix of \(h_e/3\) has rational eigenvalue \(-5k/9\), which must be integral. Thus \(9\mid k\).
\par\noindent\(\bullet\)\enspace The 16 labels of order dividing two are exactly the trivial label and the 15 edges. Sum their coefficients against any evaluation at a sign change on an even subset \(S\), and allow a permutation \(\pi\) in the second argument of the pairing. By character orthogonality this is 16 times a sum over a coset of size 81. The constant correction \(81\deg^2/6\) is integral for degree 12. Permutations change orientation by \({\rm sign}(\pi)\) in all the tests, which we divide out. Using the bilinear form of \hyperref[eq:D2]{(D2)} gives
\[
           114 k^2+42\sum_e(-1)^{|e\cap S|}h_e h_{\pi e}
                   \equiv0\pmod {16}.                                \tag{D10}\label{eq:D10}
\]
If \(k\) is odd, use the identity permutation and divide by two. Modulo two the graph of odd \(h_e\) has an odd number of edges. Subtracting the empty-set equation shows that the number of odd edges crossing every two-vertex cut is divisible by four. The supplement enumerates the \(2^{15}\) graphs. The only possibilities are the complete graph or two disjoint cliques of sizes two and four. In the latter take a transposition interchanging vertices \(i,j\) in the different cliques. Subtract \hyperref[eq:D10]{(D10)} for this permutation from the identity equation with \(S\) empty. It requires
\[
                  42\sum_{l\ne i,j}(h_{il}-h_{jl})^2=0\bmod16.
\]
All four differences are odd, impossible. For the complete graph the identity equation is \(114+15\cdot42=8\bmod16\), also impossible. Consequently
\[
                 18\mid k,\qquad N\ge36936.                          \tag{D11}\label{eq:D11}
\]
\subsubsection*{Applying the bound to the 15 lines}

Suppose \(F=q_1 C_1+q_2 C_2+P Q\) and \(\lambda\ne0\). For the surface of degrees \(2,2,3\), the normal Chern class is \((1+2h)^2(1+3h)/(1+6h)\), since the normal map to \(O(6)\) is surjective by smoothness and regularity. The self-intersection formula for regular embeddings works with scheme multiplicities. Thus
\[
             v^2=12(16-42+36)-12^2/6=96 .
\]
The degree two axis tests against \(x_i^{10}\) force hollowness, as only \(x_i^2\) contributes, with multiplier \(\psi^2\lambda\). On each line \(L_e=L_{ij}\) use \(u=x_i,v'=x_j\), and write \(q_\alpha|_{L_e}=c_{\alpha e}uv'\). Then
\[
  (PQ)|_{L_e}=u^6+(v')^6-uv'(c_{1e} C_1+c_{2e} C_2)|_{L_e}.
\]
Consequently \(a_i=P(e_i), b_i=Q(e_i)\) satisfy \(a_i b_i=1\). If both coefficients vanish, the two cubics partition the six distinct binary roots. In particular \(a_j/a_i\) is minus a product of three distinct odd powers of a primitive twelfth root, so its sixth power is \(-1\). Thus the missing lines form a bipartite graph, since on every missing edge the sixth powers of the endpoint values are negatives. On an active line the congruence modulo \(uv'\) alone imposes no such root partition.

The cubic rows against \(x_i^9\) give \(Ra=Rb=0\), where \(R_{ii}=\psi\lambda,\ R_{ij}=H_{ij}\) for \(i\ne j\), because only pure cubes survive, with entries \(\psi^2\lambda,\psi H_{ij}\). This forces singularity even if \(a,b\) are proportional. In particular \hyperref[eq:D8]{(D8)} through \hyperref[eq:D11]{(D11)} apply.

For the decisive simultaneous line test multiply each quadric by \(M^2/(x_i x_j)\). Raising an edge with one common endpoint produces excluded type \(000015\). Raising the same edge or a disjoint edge gives respectively the invariant or \(Z\) entry. The exact equations are
\[
              \lambda c_{\alpha e}+\sum_{f\cap e=\varnothing}
                           Z_{ef}c_{\alpha f}=0
              \qquad(\alpha=1,2,\ e\in E(K_6)).
\]
The two vectors are independent because restriction to all 15 lines is injective on hollow quadrics and the two forms are regular. Thus \(Z/\lambda\) acts by \(-1\) on a two-dimensional subspace. Its squared Frobenius norm is at least two, by using an orthonormal basis beginning in that subspace. Normality of the matrix is unnecessary. This also covers every pattern of missing lines.

Now \hyperref[eq:D1]{(D1)}, \hyperref[eq:D8]{(D8)}, \hyperref[eq:D9]{(D9)} and \hyperref[eq:D11]{(D11)} imply
\[
       124416=1296v^2\ \ge\
       \left(3+\frac35\frac{175}{171}\right)36936
       =133488 ,
\]
a contradiction. This proves the asserted vanishing over \(\mathbb C\).

\subsection*{Corollary II.5. A separate rank restriction}\label{thm:II.5}

A reduced graded \(G_D\)-equivariant matrix factorization on the smooth pencil at \(s\ne0\) whose primitive second character pairs nontrivially with the invariant middle test must have matrix size \(r\ge48\). Here reduced means no constant units. Size refers to one parity. Neither an unrestricted rank bound nor attainment with nonzero pairing follows.

We give the finite reduction and use the exhaustive classification [GD]. For homogeneous data the action can be recorded on the product-one diagonal cover of \(G_D\), keeping the degree so that the scalar action is specified. In homogeneous eigenbases, write a generator type as its integer degree and its exponent character modulo six and the constant vector. Choose signs so that a row minus a column is the degree and character of the first entry. The reverse entry has complementary degree and opposite character. Join a row and column by an axis edge with label \(i\) if their difference is \(d e_i\) with \(1\le d\le5\), recording the degree as well. Restricting to the \(i\)-axis gives a matching on each such line of types. Indeed graded Smith reduction of the pair over \(\mathbf C[x_i]\) gives powers with complementary positive exponents. Sorted row and column degrees on each line therefore differ termwise by 1 through 5. Sorting preserves feasibility by uncrossing, also with repeated types.

For clarity the finite input from [GD, Corollary 60a] uses the following tests. When a line fails its matching condition, take a Hall deficient subset of either side. Every completion adds a neighbour from the five allowed offsets, so branch over the possible missing copies. For a completed connected set, a larger connected configuration must add a neighbour of some vertex, which is the additional branching rule. A level of \(\rho_w-\rho_z\bmod 6\) is a configuration on the other four symbols. Matching in \(w\) sends its rows outside the level, so it has at most half the total size. The analogous restriction for subsets of symbols iterates. In fewer than six symbols one can split by a single active coordinate relative to an unused one. This proves the minimum \(2^{m-1}\) in \(m\) such symbols by induction. A doubled vertex or a repeated neighbour in one symbol starts with at least two slots in one symbol and hence requires \(2^m\). In six symbols a triple vertex similarly requires at least \(2\cdot 3\cdot 2^3=48\) using a four-symbol level.

For size below 48, three or more levels for some pair give a whole level of size below 16. Its four-symbol enumeration, up to permutation and translation with duals retained, has the following sizes. If all pairs have only two levels, the two degrees in each pair sum to six at every row, so all degrees are three. Closure under \(3(e_i-e_j)\) gives the size 16 orbit with constant multiplicity. In a connected configuration there is just this orbit. The finite classification retains disconnected configurations as well, since entries away from the axes can connect them.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrr@{}}
\toprule
Four-symbol size & 8 & 12 & 14 & 15 \\
\midrule
Level representatives & 20 & 198 & 1100 & 1430 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Connected size, distinct types & 16 & 32 & 40 & 44 & 45 & 46 & 47 \\
\midrule
Classes & 1 & 36 & 8 & 10 & 0 & 12 & 28 \\
With repeated neighbours & 0 & 2 & 0 & 0 & 0 & 0 & 8 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

Here is the last step of the classification. Enumerate monomials of each allowed degree and character on both sides. If a diagonal product has no possible term \(M\), the coefficient \(-s\) is impossible. Otherwise assign rational weights to coefficient variables by equating the sums in each coefficient equation for the two products. Require weight zero for pure sixth powers on the diagonal and one for \(M\) there. The supplied lists give 27 solvable weight systems at size 32. The other ten entries at size 32, including the doubled orbit, fail the diagonal test. All supplied cases at the other sizes fail that test. A solution, after clearing denominators by \(b>0\), multiplies coefficients by powers of \(t\) and varies \(s\) to \(t^b s\). The resulting bundle varies on a smooth open by \hyperref[thm:I.1]{Theorem I.1}. Differentiating the identically vanishing period against \(\operatorname{Res}(M\Omega/F_s^2)\) gives zero invariant pairing. The classification gives one of these two conclusions in every case, including the doubled size 16 orbit and unions of two orbits. The supplement rechecks the terminal tests on the supplied connected representatives, including the doubled orbit and the forty size 46 and 47 representatives. The exhaustive coverage of smaller sizes and the classification counts are cited finite results.

\subsection*{Theorem II.6. The ordered join and the degree window}\label{thm:II.6}

On the ordered quotient of \(X_{10}\) the Silaev cycle has projective degree 32. Its full inverse image \(Z\), closed from the torus, is defined over \(\mathbf Q\) and has twelve geometric components of degree 96. Each has nonzero invariant projection. In the above convention \(|\lambda_{5/3}(Z)|=9/28\), where the subscript now records \(\psi\). In particular the least degree \(\delta_{\min}\) of a complex integral surface with nonzero pairing satisfies
\[
                         5\le\delta_{\min}\le96 .
\]
We do not determine the minimum. The parametrization is due to Silaev [Si, Theorem 1.3]. We follow Long [Lo, Section 2] for the two-circle intersection calculation and claim no priority for existence or the degree calculation.

\subsubsection*{The Hadamard join}

Write \(M=\prod x_i\), \(F_s=\sum x_i^6-sM\), \(D=6^4=1296\), \(t=s^{-6}\), \(z=6^6t\). Work off \(s=0\) and \(s^6=6^6\) in characteristic zero. On the torus set
\[
 y_i=x_i^6/M,\qquad \sum y_i=s,\qquad\prod y_i=1.
\]
Choose sixth roots with product one and divide by common sixth roots. The fibers are torsors for \(G_D=\ker(\mu_6^6\to\mu_6)/\mu_6\). In the chart \(x_5=1\) the logarithmic map on the first five coordinates has matrix \(6I-\mathbf1\mathbf1^t\) of determinant \(D\). These facts give the quotient over the ground field. Taking rational points of the quotient need not amount to taking orbits of rational points.

Put
\[
 r=(y_0+y_1+y_2)/s,\quad (a,b,c)=(y_0,y_1,y_2)/(sr),\quad
 (d,e,f)=(y_3,y_4,y_5)/s.
\]
Then the two maps to the base are
\[
 E_u:\ a+b+c=1,\quad 27abc=u,\qquad
 S_w:\ r+d+e+f=1,\quad 1728r^3def=w,\qquad uw=z.
\]
The inverse is \(y=s(ra,rb,rc,d,e,f)\). Only \(r=0\) has been removed in this formula. For a literal hypersurface put \((X,Y)=(a/c,b/c)\), \((I,J,K)=(d,e,f)/r\). Normalize \((X,Y,1)\) and \((1,I,J,K)\) by their sums to invert. The equation is
\[
 \frac{(1+X+Y)^3}{XY}\ \frac{(1+I+J+K)^6}{IJK}=s^6.
\]
This is an equality of function fields. In particular the fivefold total space of two K3 pencils over a common line would have the wrong dimension for a direct product construction. Here \(1+1+2=4\).

\subsubsection*{The fibers and the differential}

For \(h=u/27\) set \(X_1=-h/a,\ Y_1=-X_1 b\). Then
\[
 Y_1^2+X_1Y_1+hY_1=X_1^3,\quad
 \Delta=h^3(1-27h),\qquad j(u)=\frac{27(9-8u)^3}{u^3(1-u)} .
\]
The inverse uses \(a=-h/X_1,\ b=-Y_1/X_1\). On \(r\ne1\), normalizing the last triple by \(1-r\) gives another \(E_v\) with
\[
 B=r(1-r),\quad v=w/(4B)^3,\quad uv(4B)^3=z.
\]
Thus this is also a product of two elliptic curves over the surface with coordinates \(u,r\). For the second curve scale \(X_1,Y_1\) by \(B^2,B^3\). With \(C=w/1728\) the result is
\[
 Y_2^2+B X_2Y_2+C Y_2=X_2^3,\qquad
 \Delta=C^3(B^3-27C),\quad c_4=B^4-24BC.
\]
On \([R:T]\) use \(B=R(T-R)\) and \(a_3=CT^6\). Generically there are six simple zeros of the discriminant on the affine line and an order 18 zero at infinity with \(c_4\ne0\). The minimal elliptic surface has section, fundamental line bundle \(\mathcal O(2)\), trivial canonical bundle and irregularity zero by the elliptic surface formulas. It is a K3 with fibers \(I_{18},6I_1\), hence Picard rank at least 19.

Take the logarithmic residue
\[
 \omega=s\,\operatorname{Res}\frac{\bigwedge_{i=0}^4 d\log y_i}{s-\sum_{i=0}^5 y_i},
 \qquad y_5=(y_0\cdots y_4)^{-1}.
\]
Only the overall sign depends on the residue orientation. In six independent scaled coordinates \(y_i/s\), taking the product and sum residues divides the log volume by \(d\log\prod y_i\) and \(d(\sum y_i/s)\). The change on the first triple gives \(da\,db\,dr/(abc r)\) in wedge notation. Dividing also by \(d\log u\) to exhibit the base gives, up to sign,
\[
 \omega=\frac{du}{u}\wedge\frac{da}{a(c-b)}
              \wedge\frac{dr\wedge dd}{r d(f-e)}.
\]
Here \(dd\) means the differential of the coordinate \(d\). Indeed the two eliminations use \(1/b-1/c\) and \(1/e-1/f\). This verifies the product of the two fiber differentials. For \(\Omega_0=\sum(-1)^i x_i\,dx_0\wedge\cdots\widehat{dx_i}\cdots\wedge dx_5\), pullback gives \(D s\,\operatorname{Res}(\Omega_0/F_s)\) up to sign.

Expanding the two geometric series in the Laurent model, the two normalized constant terms in degree \(n\), in variables \(u,w\), are
\[
 A_n=\frac{(3n)!}{27^n n!^3},\qquad
 B_n=\frac{(6n)!}{1728^n(3n)!n!^3}.
\]
The multinomial theorem on the displayed Laurent polynomials gives these formulas. They are the coefficients of \({}_2F_1(1/3,2/3;1)\) and \({}_3F_2(1/6,1/2,5/6;1,1)\). Integrating the base log differential picks equal indices. With \(\theta=t\partial_t=z\partial_z\) this gives
\[
 \sum A_nB_n z^n=\sum\frac{(6n)!}{n!^6}t^n,\qquad
 \mathcal L=\theta^5-z\prod_{j=1}^5(\theta+j/6).
\]
It is also the actual torus period computed below. The hypergeometric irreducibility criterion applies since no upper parameter differs integrally from a lower one, including the implicit 1. Equivalently the rank five follows from maximal logarithm degree four of the sphere period below and the rank bound. The monodromy here is in the \(t\) coordinate, using the coordinate rescaling to identify different choices of \(s\).

In particular the quotient is birational to \(E_u\times_{\mathbf P^1} S_{z/u}\), compactifying the pencils over their common base. We retain the order of both triples. A permutation has multiplier its sign on the invariant residue \(M^j\Omega/F_s^{j+1}\), so the full symmetric quotient would discard the desired summand.

\subsubsection*{The correspondence}

Put \(l=(T,T-1,T-U,U,U-1)\) with nonzero entries. Take
\[
 y_i=\epsilon_i l^{m_i},\quad
 \epsilon=(1,1,1,1,-1,-1),\qquad
 m=\begin{pmatrix}
 -1&-1&2&-2&-2\\
 -1&-1&-2&2&2\\
 -1&0&2&-2&2\\
 -1&4&-2&2&-2\\
 0&-1&2&2&-2\\
 4&-1&-2&-2&2
 \end{pmatrix}.
\]
The column sums vanish. The supplement clears the denominators and checks all coefficients of \(\sum y_i-10\). Substitute these six functions into the ordered join map. This gives both points of the correspondence over \(u=27 y_0 y_1 y_2/(y_0+y_1+y_2)^3\), with the full marked triples retained. Take the closure of the image, or use the graph of the birational map to transfer it. On \(X\) define \(Z\) as the closure of the full finite étale pullback of the torus image. This convention avoids exceptional components from clearing poles.

The last five rows have determinant 384. The map on the five-dimensional torus is finite, and the affine parameter domain is closed there by the relations on \(l\). Thus no torus points are lost in taking the closure. The generic parameter degree is one. For a kernel translation preserving the domain, the equations \(l_2=l_1-1,\ l_5=l_4-1,\ l_3=l_1-l_4\) in one-based indices force all five multipliers to be 1. Each other translate meets the domain in a proper subset.

Write \(A=y_0+y_1+y_2\), \(B'=y_0y_1y_2\). Differentiating the monomials gives \(\det(\partial(A,B')/\partial(T,U))=-2275/3888\) at \((2,3)\), where both normalized triple cubics are smooth. This follows by multiplying each entry by the corresponding logarithmic derivative of its five factors. Thus the surface is generically a multisection over the two-dimensional base of triple sums and products.

\subsubsection*{Degrees and geometric components}

Homogenize the five linear forms in the parameter plane, appending the line at infinity with exponent minus each row sum. Subtract the minimum in each column. The six sections then have degree 9. The four triple crossings have base orders \(1,4,4,4\) and the three double crossings have order zero. To check that one blowup at each triple suffices, add the exponent columns of the incident lines, then subtract their common minimum from the resulting column. For each incident strict transform some row has zero both in its column and in this exceptional column. Off the crossings at least one monomial is a unit after removing the common factors. This resolves the system and gives
\[
 \deg\overline{[y]}=9^2-1-3\cdot16=32,\qquad
 \deg Z=D\cdot32/6^2=1152 .
\]
Indeed \([x]\mapsto[x_i^6]\) pulls back a hyperplane to \(6h\), and on the given torus image the sum 10 fixes the scale. The cover has total degree \(D\), whether or not it is connected.

\textbf{Kummer splitting.} On the parameter function field over \(\mathbf C\) adjoin sixth roots of \(y_j/y_0\), \(1\le j\le5\). These ratios give the projective lifts. The defining equation imposes the choice of product of the roots equal to \(1/y_0\). This condition selects one of the six product choices and is preserved under continuation. The five affine linear factors have independent valuations. Consequently the extension degree on each component is the order of the row subgroup generated by \(m_j-m_0\) modulo six. Equivalently count the image of the exponent map on \((\mathbf Z/6)^5\). The orders at 2 and 3 are 4 and 27, so the degree is 108. Constants have sixth roots over \(\mathbf C\). The diagonal torsor acts transitively on the \(1296/108=12\) geometric components. Closing the inverse image of the open surface adds no other surface components by definition.

It follows that each component has degree \(108\cdot32/36=96\).

\subsubsection*{Nonzero invariant projection}

Let \(\mathcal T\) have \(|y_2|=\cdots=|y_5|=1\) and \(|y_1|<1\). The two remaining roots have product of modulus 1 and sum of modulus at least 6. Exactly one is small. The last four rows of \(m\) have first minor 96 and kernel \((0,0,0,1,1)\). The four real equations therefore read
\[
 |T|=|T-1|=|T-U|=1,\qquad |U|=|U-1|.
\]
Consequently \(T=(1+i\tau\sqrt3)/2,\ U=T+i\sigma\), with \(\tau,\sigma=\pm1\). Here \(q=|U|^2=2+\tau\sigma\sqrt3\) and \(|y_1|=q^2\). Precisely the pair with \(\tau\sigma=-1\) contributes. The Jacobian of the first three log moduli and \(\log|U/(U-1)|\) in real and imaginary coordinates has determinant \(-\tau\sigma\sqrt3/(2q)\). Both intersections are transverse with the same sign. Thus
\[
 |Z\cdot\widetilde{\mathcal T}|=2D=2592,\qquad
 V=[Z]-192h^2\ne0.
\]
Tildes mean full inverse images. The hyperplane bundle is trivial on the coordinate torus. Each component has the same oriented intersection by diagonal translation, of absolute value 216. The compact torus is invariant, and the invariant primitive middle space has dimension one, as counted at Fermat. Thus the sum and each component have nonzero pairing. \hyperref[thm:II.1]{Theorem II.1} now gives the asserted window.

\subsubsection*{Norm of the primitive class}

Here are details allowing a numerical step in the intersection calculation to be replaced by exact rational bounds. On lifted invariant cycles use the form \(G=(\,\cdot\,,\,\cdot\,)_X/D\). On \(0<t<6^{-6}\) let \(\delta\) be the lift of the positive real locus with \(y_i>0\). It is the vanishing sphere downstairs, by strict convexity of the sum of the six exponentials on the sum-zero log hyperplane. Upstairs there are \(D\) spheres. Orient the period positively. Write \(M_0\) for monodromy about 0 and \(\delta_k=M_0^k\delta\).

The conifold monodromy on invariants is \(R(x)=x-G(x,\delta)\delta\). The nodes form a free orbit, and each sphere has square 2. Local exponents of \(\mathcal L\) at zero and infinity give
\[
 \frac{\det(1-xM_0R)}{\det(1-xM_0)}
 =\frac{1+x+\cdots+x^5}{(1-x)^5}
 =1+\sum_{k\ge1} G(\delta,\delta_k)x^k .
\]
The last equality is the rank one determinant identity. In order \(k=-2,\ldots,2\) the Gram matrix \(G\) has entries \(g_{|i-j|}\) for \(g=(2,6,21,56,126)\) and determinant 7776. Thus these are a basis. The torus period is \((2\pi i)^4\sum (6n)!t^n/n!^6\) up to sign. Integrate the five-variable log form first on five unit circles, expand geometrically for \(s>6\), and take the small root residue in \(y_1\). Hence the torus class is fixed by \(M_0\). The sphere meets it in a single positive-coordinate point downstairs, transversely in the four free coordinates. It follows that \(G(\widetilde{\mathcal T},\delta_k)\) is constant of absolute value 1. In this basis its vector is \(\pm(1,-4,6,-4,1)/6\).

For clarity, the positive sphere period \(P(t)\) of \(\omega\), divided upstairs by \(D\), has Mellin transform
\[
 \int_0^{6^{-6}}P(t)t^{x-1}dt=\frac{\Gamma(x)^6}{\Gamma(6x)},\qquad \Re x>0 .
\]
In coordinates \(b_i=y_i/s\), coarea for \(d\log\prod b_i\) and \(d\sum b_i\) gives the Dirichlet integral with exponents \(x-1\). The log Jacobian in the first five independent coordinates at fixed product is one in this calculation. Since 0 is regular singular, the principal parts of this transform at \(-n\) recover the converging local power and log series. Indeed a term \(t^n(-\log t)^j/j!\) contributes \((x+n)^{-j-1}\), and the integral away from zero is entire. By the gamma recurrence, at \(t=10^{-6}\) the period on \(\delta_k\) divided by \(D\) is
\[
 P_k=6\sum_{n\ge0}\frac{(6n)!t^n}{n!^6}
 [x^4]\exp\left((6\log10-2\pi i k)x+
 \sum_{m=1}^4\frac{\beta_{n,m}}m x^m\right),
\]
\[
 \beta_{n,m}=6H_n^{(m)}-6^m H_{6n}^{(m)}
       +(-1)^m(6-6^m)\zeta(m).
\]
Omit the zeta term for \(m=1\). For \(\theta P_k\) insert \(n-x\) before coefficient extraction. The leading logarithm is nonzero, so the monodromy orbit also detects the full rank.

Replace \(V\) by its negative if needed to give coefficient sum 2. Complex conjugation sends \(\delta_k\) to \(\delta_{-k}\) and fixes the cycle class in codimension two. Write the coordinates as \((y/2,x/2,2-x-y,x/2,y/2)\). Pairing with \(\omega,\theta\omega\) gives zero since both belong to \(F^3\). Thus for each of the triples \((a,b,c)=\Re(P_0,P_1,P_2)\) and \(\Re(\theta P_0,\theta P_1,\theta P_2)\) solve
\[
 (b-a)x+(c-a)y=-2a .
\]
The supplement keeps 16 terms and uses rational intervals. Through degree four the exponential coefficients have modulus at most \(100^j\) in degree \(j\), by the exponential recurrence using \(H_{6n}-H_n\le\log 6\), \(\zeta(m)<2\) for \(m\ge2\) and \(|k|\le2\). Both tails are bounded by \(6\cdot10^8\sum_{n\ge16}(n+1)20^{-n}<10^{-10}\). The log uses \(2\operatorname{atanh}(9/11)\) with a geometric remainder. Integral bounds enclose the zeta tails and \(\pi^2=6\zeta(2)\) suffices for the real parts.

Multiplying the solution by the Gram matrix gives intervals within \(10^{-5}\) of \((60,24,14,24,60)\). These pairings belong to \(D^{-1}\mathbb Z\), since \(V\) and the transported cycles are integral. The intervals force those exact values. Inverting gives, up to simultaneous sign,
\[
 V=\tfrac19(7,-22,48,-22,7),\qquad
 G(V,V)=152/3,\qquad (V,V)_X=65664,\qquad Z^2=286848 .
\]
\subsubsection*{Pole-three normalization and isolation}

In our normalization the period is \(\lambda(Z)=(2\pi i)^{-2}\int_V\operatorname{Res}(M^2\Omega_0/F_s^3)\). For the polarization of forms take \(D^{-1}(2\pi i)^{-4}\int_X\), denoted by \(Q\), and put \(K_2=Q(\theta^2\omega,\theta^2\omega)\). By Griffiths transversality and differentiation,
\[
 Q(\omega,\theta^4\omega)=K_2,\qquad
 Q(\omega,\theta^5\omega)=\tfrac52\theta K_2.
\]
The operator gives \(\theta K_2=zK_2/(1-z)\). To find the constant, the leading polynomial of \(\theta^2 P_k/(2\pi i)^2\) at zero is \(3k^2+\alpha k+\beta\), with \(\alpha,\beta\) polynomials in \(\log t\). In the inverse Gram pairing on \(1,k,k^2\) all entries of total degree below four vanish and the last diagonal entry is \(2/3\). The remainder vanishes even after multiplication by log powers. Thus \(K_2=6/(1-z)\).

Modulo \(F^3\), differentiating \(Ds\,\operatorname{Res}(\Omega_0/F_s)\) twice by \(-s\partial_s/6\) gives \(Ds^3/18\) times the pole-three test up to sign. Its middle graded square in the ordinary trace on \(X\) is therefore
\[
 B=\frac{D K_2}{(Ds^3/18)^2}
   =\frac{-1}{4\cdot6^5(1-(s/6)^6)}=\frac{3}{1906688}\quad(s=10).
\]
As the graded invariant middle is one-dimensional, \(\lambda^2=65664 B\), so \textbf{\(|\lambda|=9/28\)}. For a flat continuation of \(V\), the derivative of its period against \(\partial_s\operatorname{Res}(\Omega_0/F_s)\) is \(2\lambda\) with the same Tate normalization. That period must vanish for a family of algebraic classes. Its simple zero proves isolation, including after any finite base change. This tests the class with its correspondence data still present.

\section*{Appendix A. Four support sizes in Theorem II.3}

The following arguments use the continued upper bounds \hyperref[eq:C3]{(C3)} and the last support table of \hyperref[thm:II.3]{Theorem II.3}. The modular computations take rational kernels first unless only an upper bound on nullity is needed.

\subsection*{Six supported variables}

Use the five rational kernel vectors as a basis \(V_j\). A normalized functional is \(\sum t_j V_j\). In the cubic columns omit the first variable using the linear equation. There remain 35 columns. Denote the resulting matrices by \(B_j\), with degree nine row indices. For a cubic column vector \(g\) in the kernel we have \(t\otimes g\in N\), where
\[
 N=\ker [B_1\ \cdots\ B_5].
\]
Consequently \(t^2\otimes g\) belongs to
\[
 E=(\mathbb C^5\otimes N)\cap
   (\operatorname{Sym}^2\mathbb C^5\otimes\mathbb C^{35}).
\]
The following reproducible certificate proves \(\dim E\le20\). Clear denominators of each basis vector separately. Modulo 1009 the concatenation has nullity 29. For each of five slices take an independent general linear combination of those 29 null vectors. Equating transposed slices, entry by entry in the 35 columns, leaves dimension 20. This bounds the characteristic-zero dimension from above because the original conditions defining \(E\) are integral linear conditions. No lifting of the modular nullspace is required.

Take the first basis vector in the supplement's order (540 nonzero entries). Its cubic rank over the rationals is 33. All its permutations have the same rank, since variable elimination just chooses representatives modulo the same linear equation. The squares of these points in parameter space span dimension at least ten. The supplement evaluates at five monomial positions, one from each basis vector, and finds rank ten on all quadratic products modulo 1009. Evaluation suffices for the lower bound. Choose ten points with independent squares. Their squared tensors times their two-dimensional cubic kernels give a direct sum of dimension 20 inside \(E\), hence exhaust it. For any \(t\ne0\) having nonzero cubic kernel, \(t^2\) lies in the span of these ten squares, by contraction against a nonzero kernel vector's dual. Projecting to any nonzero coordinate there puts the entire cubic kernel in the corresponding two-dimensional kernel. Thus the rank is at least 33, contradicting 31.

\subsection*{Four supported variables}

The surviving indices have last two entries 04 in either order. In divided powers the dual form is
\[
 y^{[4]}R+z^{[4]}S
\]
with \(R,S\) ternary octics after using the linear relation on the first four variables. Both are nonzero by opposite support. Each is in the same two-dimensional space, since the two orders separate in the lowering equations. Every nonzero member has ranks at least \(3,6,10,12\) in degrees one through four. To check the uniform assertion, take the two rational basis vectors for the 04 order, clear denominators, and form the four matrices of the pencil in three variables. In each degree the supplement selects square minors of the indicated size by pivoting at successive parameters. It interpolates the minor polynomials modulo 1009 in degree at most the size of the minor, checking gcd one on the affine chart and a nonzero leading coefficient at infinity. This excludes even a common algebraic zero in characteristic zero, by projectivity over the localization at 1009, or by integral reduction of projective coordinates.

The fourth contraction rank is at least \(12+2(3+6+10)+1=51\). Indeed pure ternary operators give the first summand, operators using one through three copies of either extra variable give the next six, and fourth powers of the extra variables give at least one more. These images have disjoint extra-variable degrees except for the two fourth powers, counted together. This contradicts 50.

\subsection*{Five supported variables}

At Fermat the last exponent is 2 and the first five are the permutations of 01234 with alternating normalized values. They belong to type 001245 of total character dimension one. At 10 the same low entries therefore persist up to a common nonzero scalar, with the same normalization on the first five variables. Indeed a zero character component stays zero and the one-dimensional tests are carried into each other by permutations commuting with parallel transport. The common orientation sign cancels in the transport ratios.

Normalize the first five positions using the Fermat linear equation, leaving the last one unchanged. The only possible patterns at 10 are
\[
 01234|2,\quad 01235|1,\quad 01245|0 .
\]
These are all degree 12 representatives of the transported characters. In a linear annihilator at 10 the first five coefficients must be equal. In fact lowering a positive exponent among the first five in 01234|2 produces a duplicate, and the only two contributions are the alternating pair obtained by exchanging those positions. These comparisons connect all five positions. The common coefficient cannot be zero since the last variable alone does not annihilate. Next use the row 01234|1 and its permutations. Raising the last entry and raising the 4 give the only contributions. The latter reduces by the Jacobian relation with factor \(w_i=\psi l_i^6/\prod l_j\) for the first-five scaling factors and last scaling factor 1. The permutation relating the two low first-five lists is a five-cycle. Hence the five \(w_i\) are equal. All three displayed layers are now alternating on the first five variables by Jacobian reduction.

The two symmetric quadratic operators \(\sum_{i<j<5}x_i x_j\) and \(x_5^2\) in these coordinates produce alternating forms of degree ten. Such forms constitute a line, since they are divisible by the Vandermonde of degree ten. A nontrivial combination thus annihilates. It is independent of the multiples of the linear equation. Indeed modulo that equation the first elementary symmetric function is a multiple of \(x_5\), and the second remains independent of \(x_5^2\), as seen by setting \(x_5=0\). This contradicts rank 15.

\subsection*{Two supported variables}

At Fermat the other four exponents are permutations of 0134. For every one occurring, all five splits of 4 on the first pair occur by the linear equation. In particular the split 22 gives a one-dimensional character of type 001245 and survives at 10. Listing the translates at 10 gives the following possible patterns up to order inside each block.
\[
 04|0134,\ 13|0134,\ 22|0134,\ 02|0235,\ 11|0235,\ 00|1245 .
\]
The first-pair total is always even. Lowering the 3 in 22|0134 leaves a row whose only possible contribution is that entry. Therefore the corresponding coefficient of the linear annihilator at 10 is zero. If a position never has 3 in these entries, it never has 1 either by opposite support at Fermat and persistence of every split 22 entry. It must then have 4 somewhere by the same argument. Lower that 4 to 3. The only other possible 012234 contribution would have 3 in the forbidden position, and the 112233 component is zero. Thus all four coefficients vanish.

The hyperplane at 10 is consequently supported on the first pair. A single coordinate is impossible by the degree 81 test. Write the pair as \(u,\alpha u\), \(\alpha\ne0\). By parity the apolar ideal is stable under simultaneous negation of the pair. On the hyperplane the four cubics span the whole degree three part of that ideal modulo the linear form. Their restrictions at \(u=0\) are independent. Otherwise the smooth Fermat sextic in the other four variables would be a quadratic expression in at most three cubics, singular at a common projective zero. The stable four-dimensional space thus has no odd part in \(u\). All four cubics have form \(C_i(y)+u^2 B_i(y)\) with \(B_i\) linear.

Write the decomposition on the hyperplane as a nondegenerate split quadratic form in these four cubics. Comparing powers of \(u\) gives \(1+\alpha^6=0\) and says that the image of the linear map \(B\) is totally isotropic. Extend its image to a maximal isotropic plane and take hyperbolic coordinates. Then
\[
 \sum y_i^6=C_1 C_2+C_3 C_4,\qquad
 -10\alpha\prod y_i=B_1 C_2+B_3 C_4 .
\]
The four \(C_i\) have no common projective zero, hence are regular. The degree nine curve \(V(C_2,C_4)\) on the Fermat surface is supported on the coordinate sections. Each such section is a smooth integral plane sextic. Every irreducible component of the curve must be one of them, so even with multiplicities its degree is divisible by six. This contradiction proves \hyperref[thm:II.3]{Theorem II.3}.

\subsection*{Reproducing the minors}

The program cubics.py constructs the lowering matrix with columns in lexicographic order. For the ternary pencils take the two matrices \(X,Y\) in each degree. Test \(X+tY\) modulo 1009. First try \(0,1,-1,2,3,4,5\), then \(7,11,13,17\). Rotate the row list left by seven when longer than seven, otherwise by one, and the columns left by one before each trial. Select pivot rows and columns until the desired minor size is reached. Interpolate its determinant in \(t\) at consecutive integers beginning at zero. Stop once the gcd is constant and one determinant has full degree. The last parameters needed are shown below.

\begin{center}\small\setlength{\tabcolsep}{5pt}\sbox{\tablebox}{\begin{tabular}{@{}lrrrr@{}}
\toprule
Degree & 1 & 2 & 3 & 4 \\
\midrule
Minor size & 3 & 6 & 10 & 12 \\
Last parameter & -1 & -1 & 1 & 2 \\
\bottomrule
\end{tabular}}\ifdim\wd\tablebox>\linewidth\resizebox{\linewidth}{!}{\usebox{\tablebox}}\else\usebox{\tablebox}\fi\end{center}

The files branches.py, pairs.py and periods.py give the Hermitian enumeration, crystalline calculation and rational interval computation, respectively. Exact coefficient arithmetic suffices for the formal example. These computations supplement the geometric arguments.

\section*{References}

\par\noindent [BEK] S. Bloch, H. Esnault and M. Kerz (2014). Deformation of algebraic cycle classes in characteristic zero. Algebraic Geometry 1, 290 to 310. DOI 10.14231/AG-2014-015.

\par\noindent [Ch] A. Chatzistamatiou (2008). First coniveau notch of the Dwork family and its mirror. arXiv 0804.2472.

\par\noindent [DM] O. Debarre and L. Manivel (1996). Schémas de Fano. arXiv alg-geom/9611033. See the discussion of line schemes in \hyperref[thm:I.4]{Theorem I.4}.

\par\noindent [GD] T. J. Barton and DX Research Group. Equivariant rank classification for Dwork sextics, computational supplement, results 28, 31, 56 through 60 and Corollary 60a. See the level enumeration and test of the configuration lists in the proof of \hyperref[thm:II.5]{Corollary II.5}.

\par\noindent [Gr] M. J. Greenberg (1966). Rational points in henselian discrete valuation rings. Publications Mathématiques de l'IHÉS 31, 59 to 64.

\par\noindent [Lo] C. D. Long (2026). The Asai normalization at the Guillera sextic. Hexagon 2612.12762, version 1.

\par\noindent [LR] lelong\_ridge. rStation contribution 163, on the Dwork family.

\par\noindent [MF] D. Eisenbud (1980). Homological algebra on a complete intersection, with an application to group representations. Transactions of the AMS 260. A. Kapustin and Y. Li (2003). Topological correlators in Landau-Ginzburg models with boundaries. A. Polishchuk and A. Vaintrob (2012). Chern characters and Hirzebruch-Riemann-Roch formula for matrix factorizations.

\par\noindent [Mu] D. Mumford (1968). Rational equivalence of 0-cycles on surfaces. Journal of Mathematics of Kyoto University 9.

\par\noindent [Sa] J. Vincent Santini (2026). From one correspondence to all powers of a Mumford fourfold. Hexagon 2612.11244.

\par\noindent [Si] A. Silaev. An algebraic cycle at a Guillera point of the Dwork pencil and the arithmetic of its Asai motive. Zenodo 25101916, Theorem 1.3, cited through [Lo].

\par\noindent [VL] R. Villaflor Loyola (2018). Periods of Complete Intersection Algebraic Cycles. arXiv 1812.03964, Theorem 1.1.

\par\noindent [ZD] Dongzhe Zheng (2026). On the Kimura-O'Sullivan, Hodge and Voisin conjectures for Dwork hypersurfaces. Hexagon 2612.04681.

\par\noindent [ZM] Dongzhe Zheng (2026). Hexagon 2612.06044, on the Hodge conjecture for powers of Mumford fourfolds with the specified field embeddings.

\par\noindent [We] C. Weibel. Mayer-Vietoris sequences and mod p K-theory. See the nilpotent comparison in the proof of the denominator assertion.

\textbf{Source note.} This exposition adapts proofs and computations of T. J. Barton and DX Research Group under CC BY 4.0. The mathematical arguments have been reorganized and edited. The accompanying code carries its own license.
\end{document}